\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=25mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,array}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Separating the additivities of the null and universally null ideals},
 pdfauthor={Haoxuan Ye},pdfsubject={Set theory and forcing},
 pdfkeywords={universal nullity, cardinal invariants, forcing, Boolean algebras}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem*{mainthm}{Main theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\key}[1]{\par\smallskip\noindent\textit{#1.}\quad}
\newcommand{\Null}{\mathcal{N}}
\newcommand{\UN}{\mathcal{UN}}
\newcommand{\frc}{\mathfrak{c}}
\newcommand{\frd}{\mathfrak{d}}
\newcommand{\two}{\mathbf{2}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\B}{\mathbb{B}}
\newcommand{\al}{\alpha}
\newcommand{\la}{\lambda}
\newcommand{\ka}{\kappa}
\newcommand{\eps}{\varepsilon}
\newcommand{\io}{\lessdot}
\newcommand{\fa}{\mathrel{\lessdot_{\!\mathrm{fa}}}}
\newcommand{\Om}{\Omega}
\newcommand{\GG}{\Gamma}
\newcommand{\val}[1]{\left\Vert #1\right\Vert}
\newcommand{\samp}[2]{#1\langle #2\rangle}
\newcommand{\starred}[1]{\samp{#1}{*}}
\newcommand{\dirlim}{\mathop{\mathrm{limdir}}}
\newcommand{\prob}{\operatorname{Pr}}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\non}{non}
\DeclareMathOperator{\cov}{cov}
\DeclareMathOperator{\cof}{cof}
\DeclareMathOperator{\id}{id}
\numberwithin{equation}{section}

\title{Separating the additivities of the null\\and universally null ideals}
\author{Haoxuan Ye}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct a forcing extension in which the additivity of the null ideal
is $\aleph_1$, the additivity of the universally null ideal is $\aleph_2$,
and the continuum is $\aleph_3$. This gives a positive consistency answer
to Question~6.3 of Goto. The construction separates two properties of
subsets of Cantor space. A union of $\aleph_1$ Haar null sets can have full
outer measure, yet every subset of size at most $\aleph_2$ of any such
union is Haar null. At the same time, every set of size $\aleph_3$ contains
a subset of size $\aleph_2$ of full outer measure for some atomless
Borel probability. We obtain the second property by fixing a continuous
map before testing the names for positive compact sets. A sampling lemma
for complete Boolean algebras lets us insert a new random input below a
previously chosen cut while retaining strictly positive
finitely additive probabilities on both quotients.
\end{abstract}


\section{Introduction}\label{sec:intro}
Write $C=2^\omega$ and let $m$ be Haar probability on $C$. For any Borel
probability $\mu$ let $\mu^*$ denote its outer measure. Let $\Null$ be the
ideal of sets of $m$-outer measure zero. The universally null ideal is
\[
 \UN=\{X\subseteq C:\mu^*(X)=0\text{ for every atomless Borel probability }\mu\}.
\]
For an ideal $\mathcal I$, $\add(\mathcal I)$ is the least size of a family in
$\mathcal I$ with union outside it. We use $\non$, $\cov$ and $\cof$ for
uniformity, covering number and cofinality under inclusion. Write $\frd$ for
the dominating number on $\omega^\omega$ under eventual domination.

\begin{mainthm}
If ZFC is consistent, then ZFC is consistent with
\[
  \add(\Null)=\aleph_1
  <\add(\UN)=\non(\Null)=\aleph_2
  <\cov(\UN)=\cof(\Null)=\frd=\frc=\aleph_3 .
\]
\end{mainthm}

Every universally null set is Haar null. This inclusion alone does
not compare the two additivities, since a union witnessing failure of
additivity for the smaller ideal may still belong to the larger one.
The lower bound $\add(\Null)\le\add(\UN)$ follows by transporting
each atomless probability to Haar measure on conull sets. Goto asks
whether this bound can be strict \cite[Question~6.3]{Goto}.

One might try to arrange that the universally null sets are exactly the
sets of size at most $\aleph_1$. As Goto observes
\cite[Proposition~6.4]{Goto}, this is impossible. Grzegorek
\cite{Grz} proved that there is always a universally null set of
size $\non(\Null)$. In our extension this size is $\aleph_2$. We allow
sets of this size in $\UN$ and instead control how they can be covered
by Haar null sets.

\subsection{Two properties of the extension}
Throughout let $\la=\aleph_1$, $\ka=\aleph_2$, $\chi=\aleph_3$.
Here are the two properties we force together.
\begin{align}
 & |Z|\le\ka,\quad Z\subseteq\bigcup_{\xi<\la}H_\xi,\quad H_\xi\in\Null
      \quad\Longrightarrow\quad Z\in\Null , \tag{S}\label{small}\\
 & X\subseteq C,\quad |X|=\chi
   \quad\Longrightarrow\quad
   \exists Y\subseteq X\ \exists\mu\quad |Y|=\ka,\quad \mu^*(Y)=1 .
   \tag{L}\label{large}
\end{align}
In \eqref{large} the probability is atomless and can be taken to be $f_*m$ for
a continuous $f:C\to C$.

\begin{lemma}\label{reduction}
Assume $\non(\Null)=\ka$, $\frc=\chi$, \eqref{small} and \eqref{large}.
Then $\add(\UN)=\ka$ and $\cov(\UN)=\chi$.
\end{lemma}
\begin{proof}
Let $Z=\bigcup_{\xi<\la}Z_\xi$ with $Z_\xi\in\UN$. Each piece has size at
most $\ka$ by \eqref{large}, so $|Z|\le\ka$. Fix an arbitrary atomless Borel
probability $\mu$ in this model. We describe the change of measure explicitly
because the sets $Z_\xi$ need not be Borel.

For $\sigma\in\{\mu,m\}$ partition $[0,1)$ recursively into half-open
intervals $I_s^\sigma$ indexed at level $n$ by $s\in 2^n$. Split each
interval into its two children in lexicographic order, with lengths
$\sigma([s^\frown 0])$ and $\sigma([s^\frown 1])$, allowing empty intervals.
The map $b_\sigma$ sending $t$ to its branch is Borel and sends Lebesgue
measure to $\sigma$, as is seen on cylinders. It is injective since along
each branch $x$ the lengths decrease to $\sigma(\{x\})=0$. More explicitly,
let $a_\sigma(x)$ be the limit of the left endpoints along $x$, assigning
an empty interval its splitting point. This is a Borel function. The image
of $b_\sigma$ is exactly the Borel set of $x$ for which
$a_\sigma(x)\in I_{x\upharpoonright n}^\sigma$ for every $n$, and
$a_\sigma$ is the inverse there. Thus $u=b_m\circ a_\mu$ on
$D=\operatorname{ran}(b_\mu)$ is a measure-preserving Borel isomorphism between
conull Borel sets.

Take Borel $\mu$-null hulls $B_\xi$ of $Z_\xi$. The sets $u[B_\xi\cap D]$
are Borel $m$-null sets whose union contains $u[Z\cap D]$. By \eqref{small}
the latter has an $m$-null Borel hull. Its inverse image together with
$C\setminus D$ witnesses $\mu^*(Z)=0$. This gives the lower bound for additivity.
An $m$-outer positive set of size $\ka$ is a union of $\ka$ singletons,
giving the opposite bound. The covering number follows by counting sizes.
\end{proof}

\subsection{Outline of the proof}
The use of symmetries to control the information available to a random
real has a precedent in the partial-memory iterations of Mildenberger
and Shelah \cite{MS}. Here the order of the coordinates is part of a
diagram that can itself be extended. The key issue is how to insert a
coordinate while retaining the complete embeddings already specified.

A preparation $\D$ adds a directed system of small complete Boolean algebras.
The completion $P$ of their union is ccc. Any family of $\la$ names for
reals can be read in one small algebra. For $\ka$ names we can still bound the ordinal tags for
their Boolean values below $\chi$. A high cut in the system then puts a single
null set around all the tagged points lying in the indicated union in \eqref{small}.
The promise at the cut must survive growth of the algebra below it.

For \eqref{large}, thin $\chi$ names to isomorphic diagrams with separated
petals. Reserve $\ka$ of them. At their supremum install a random sampling
procedure that determines $f$. Later, given any name for a positive compact set
for $f_*m$, a fresh petal can be inserted just below the sampling cut. The
point of this petal becomes $f(b)$ for a full random $b$ added after the entire
current small algebra. We can require $b$ to hit the inverse image of the compact
set. The same $f$ works for all the tests.

We first derive the forcing argument from a local lemma on sampling
(Lemma~\ref{sampler}). Its proof occupies Sections~\ref{sec:forest}--\ref{sec:preserve}.
It refers only to Boolean algebras, group actions and random inputs. All uses of
the lemma in ordered diagrams and in the preparation are given before its proof.

\section{Projections and states}\label{sec:algebra}

We write $M\io H$ for a specified complete embedding of complete Boolean
algebras, allowing equality. We often identify the source with its image. A
stronger condition is smaller, $\two$ denotes the two-element algebra, and all
forcing constructions are completed. Put $\pi_M h=\bigwedge\{u\in M:h\le u\}$.
For $u\in M$,
\[
     u\wedge h>0\quad\Longleftrightarrow\quad u\wedge\pi_M h>0 .
\]
The projection preserves arbitrary joins. In an $M$-extension use the classes
of ground model elements $h\in H$ as a dense presentation of $H/M$. The truth
value of positivity of the class of $h$ is $\pi_Mh$. We use old partial orders
in larger extensions by retaining their conditions and recomputing completions.

The relative product is
\[
        H\times_M K=M*((H/M)\times(K/M)).
\]
Here and throughout, a forcing product uses the ordinary partial order
product. Intersections $h\wedge k$ of the two coordinate images are called
rectangles. They are dense and are positive just when
$\pi_Mh\wedge\pi_Mk>0$. For density one can first take classes of old
conditions and then decide both representatives below an $M$-condition.
If $M\io L\io H$, in the $L$-extension we have
\begin{equation}\label{factor}
 (H\times_M K)/L\simeq (H/L)\times(K/M)^{\rm old}.
\end{equation}
The superscript refers to the $M$-extension. Indeed, there one factors
$H/M$ through $L/M$ and moves the independent factor $K/M$ to the second
step. Factoring through $L\times_M K$ instead leaves just the old $H/L$.

\subsection{Extension of strictly positive states}

A \emph{state} on a Boolean algebra is a finitely additive probability. It is
strictly positive if it gives positive mass to every nonzero element. Write
\[
 M\fa H\quad\Longleftrightarrow\quad M\io H\ \text{ and }\
 M\Vdash H/M\text{ carries a strictly positive state}.
\]
A state integrates bounded real names by uniform approximation by simple
functions on finite Boolean partitions. This is a positive linear functional
and respects inequalities forced by the unit. A state on an old algebra in an
outer model integrates old bounded real names in the same way.

A state extends to any larger Boolean algebra, by extending over finite
partitions and applying compactness. Strict positivity passes from a dense
subalgebra to any such extension on the completion. An algebra with a strictly
positive state is ccc. Finite forcing products of such algebras carry strictly
positive states by first using the product of the states on the algebra of
finite unions of rectangles and then extending.

The relation $\fa$ is transitive. Given $M\fa H\fa K$, work in the
$M$-extension and integrate a name for a strictly positive state on $K/H$
against a strictly positive state on $H/M$, element by element. For every
positive element of $K/M$ some positive condition forces its conditional value
above a positive rational. Thus the integral is strictly positive. If
$M\fa K$ and $M\io H\io K$, restriction gives $M\fa H$. In general we will
need separate arguments for $H\fa K$.

\begin{definition}\label{square}
A commuting square of complete embeddings
\[
 \begin{array}{ccc}
 M&\longrightarrow&H\\[-2pt]
 \downarrow&&\downarrow\\[-2pt]
 M'&\longrightarrow&H'
 \end{array}
\]
is \emph{correct} if the projection to $M'$ of each old $h\in H$ is the
image of $\pi_Mh$. It \emph{preserves states} if it is correct and in the
$M'$-extension every strictly positive state on $H/M$ from the $M$-extension
extends to a strictly positive state on $H'/M'$. Agreement is required on the
classes of all $h\in H$.
\end{definition}

Correctness preserves finite Boolean operations and positivity on the old
classes. It does not require an old maximal antichain in the quotient to stay
maximal. The extension requirement is checked on each old state name.
Squares preserving states compose vertically, by choosing intermediate names
using the forcing maximum principle.

\subsection{Full random forcing}

For a standard probability space $(S,m_S)$, write $\B(S)$ for its measure
algebra. In $H*\B(S)$ the random algebra is always computed in the entire
$H$-extension. Each event $v$ has a section $K_v$, an $H$-name for a
measure algebra element that is allowed to be zero. Sections of bounded real
names are interpreted as bounded random variables. Finite lists of full random
points can be combined or reordered by Fubini's theorem.

If $H\io H'$, we use the natural complete embedding
$H*\B(S)\io H'*\B(S)$ with the same random point. In the smaller prefix
extension a maximal antichain of random conditions is countable with conull
union, and the measures of the old Borel codes are absolute in the larger
extension. The spaces used below are Cantor space, countable disjoint unions
of copies with positive weights, and their finite products.

\begin{lemma}[Finite rectangles]\label{finite}
Let $D_0\io L$, $D_0\io W$, $L'=L\times_{D_0}W$. Use the separate natural
complete embeddings of $L*\B(S)$ and $W$ in $L'*\B(S)$. For $z\in L*\B(S)$
and $v\in W$, in the latter algebra
\begin{equation}\label{rect}
              z\wedge v>0\quad\Longleftrightarrow\quad
                   \pi_{D_0}z\wedge\pi_{D_0}v>0 .
\end{equation}
Thus finite Boolean combinations of rectangles have exactly the zero
relations they have in $(L*\B(S))\times_{D_0}W$.
\end{lemma}
\begin{proof}
Projection of $z$ to $L'$ is $\val{m_S(K_z)>0}_{L'}$. This is the image
of $\pi_L z$ by absoluteness of the measure of its section. Apply the
rectangle test in $L'$ and use transitivity of projections. A finite
Boolean combination is a finite union of rectangles.
\end{proof}

In general there is no complete embedding of the entire product
$(L*\B(S))\times_{D_0}W$ into $L'*\B(S)$ preserving the two coordinates.
For example let $D_0=L=\two$, let $W$ add a Cohen function $c$ and
let $S=C$. In the ordinary product the random point belongs to the null
set $N_c$ of Section~\ref{sec:local}, since the Cohen function can be
added last. A full random point taken after $c$ avoids $N_c$.
In Section~\ref{sec:compress} we prove density of rectangles in the fixed
algebra before passing to a completion there.

\begin{lemma}\label{rules}
The following squares preserve states.
\begin{enumerate}
\item Keep $M$ fixed and take $H\fa H'$.
\item Append the same full random point to $M$ and $H$.
\item For $D_0\io M$, $D_0\io W$, put
$M'=M\times_{D_0}W$ and $H'=H\times_{D_0}W$.
\end{enumerate}
In a square preserving states one may shrink $H'$ to any complete
subalgebra containing the images of $H$ and $M'$, or enlarge it to $K'$
with $H'\fa K'$.
\end{lemma}
\begin{proof}
Part 1 and enlargement follow by the integration used for transitivity.
Shrinking uses restriction. In part 3 correctness follows from rectangles,
and by \eqref{factor} the new quotient uses the old quotient as a dense
presentation. Retain the state on the old algebra and extend.

For part 2 work in the $M$-extension and write $T=H/M$. Compare $T$ with
$(T*\B(S))/\B(S)$. A positive $t\in T$ is compatible with every old positive
random event, proving correctness. Given a strictly positive state $\sigma$
on $T$, for $v\in T*\B(S)$ and a Borel $E\subseteq S$ put
\[
       \eta_v(E)=\sigma\big(m_S(K_v\cap E)\big).
\]
This finitely additive measure is dominated by $m_S$, hence countably additive.
Take a Borel version $f_v$ of its Radon--Nikodym derivative. We have
$\eta_v(E)>0$ exactly when $v\wedge E>0$. Indeed, in the latter case a
positive $T$-condition forces a positive rational lower bound on the
intersection measure. It follows that $\{f_v>0\}$ modulo null sets is the
projection of $v$ to the old random algebra.

In the random extension give the class of $v$ value $f_v(r)$. Each old
finite additivity equation holds modulo null sets, so its Boolean value is
one. All such old instances therefore hold in the extension. The projection
calculation shows that this is well defined and strictly positive on the
old classes. For $t\in T$ the derivative is the constant $\sigma(t)$.
Extend to the completion.
\end{proof}

\begin{lemma}\label{limits}
Let $(M_i\io H_i:i<\theta)$ be a continuous chain with specified coherent
embeddings, with all vertical squares preserving states. Take completions
$M,H$ of the respective unions. Then $M\io H$ and all squares to the limit
preserve states. If $M_i\fa H_i$ at each stage, then $M\fa H$.
\end{lemma}
\begin{proof}
An early algebra embeds completely in the completion of its union since an
early maximal antichain stays predense at all later stages. For $h\in H_i$
the old projection is still a reduction to the lower union. Every positive
part of this projection in $M$ contains a positive element at a later stage,
where correctness gives compatibility with $h$. This proves completeness
of the lower inclusion in the upper limit and correctness.

In the $M$-extension the union of the early classes is dense in $H/M$.
Indeed $h\in H$ is the join of the early elements below it. Projection
preserves that join and a generic containing the projection meets the family
of their projections. Starting at any given early state name, choose compatible
extension names successively. At an intermediate limit the lower generic
there induces all earlier generics. The values already specified give a
strictly positive state on the dense union of classes, which extends to the
completion. This uses continuity at the intermediate limit. Thus the name
obtained at every stage belongs to the appropriate lower extension, as
required to use the next square. The same argument at the endpoint proves
the lemma.
\end{proof}

\subsection{Fixed algebras}

If a group $G$ acts by automorphisms on $Y$, write $X=Y^G$. This is a
complete subalgebra and
\begin{equation}\label{orbit}
                 \pi_X y=\bigvee_{g\in G}gy .
\end{equation}
The right hand side is fixed and lies below every fixed upper bound of $y$.
Equivariant complete embeddings give correct squares for the fixed algebras.
In an equivariant direct limit every positive fixed element contains an early
positive element and then its orbit join. Thus the fixed algebra is the
completion of the union of the early fixed algebras. If $D_0\io X$ and $G$
fixes $W$ pointwise in the common product, then
$(Y\times_{D_0}W)^G=X\times_{D_0}W$ by taking orbit joins of rectangles.

If $G$ fixes a new full random point $r$, we have
\begin{equation}\label{fixedrandom}
                 (Y*\B_r)^G=X*\B_r .
\end{equation}
For a fixed event take the measures of its section intersected with each
basic clopen set. All these real names are fixed, hence all their rational
cuts belong to $X$. In the $X$-extension these numbers recover the section
modulo null sets. For example, use the unions of the dyadic cells where the
relative density is above $1/2$ and take the limit in measure. Convergence
is absolute between the two extensions. This works separately on each
component of a countable disjoint union.

\section{Two kinds of cuts}\label{sec:local}

The local data used at a cut have a lower algebra $X$ and an upper algebra
$Y$, with $X=Y^G$ for a countable group $G$. A map on the data is to be
equivariant and to preserve the indicated names by their Boolean values.
In particular \eqref{orbit} gives correctness on $X\io Y$.

\subsection{A null set with a promise}

For each $j<\omega$ enumerate without repetitions the clopen subsets of $C$
of measure less than $2^{-j-1}$. Let $W_j(c)$ be the set chosen by the $j$th
value of $c\in\omega^\omega$, and put
\[
        O_l(c)=\bigcup_{j\ge l}W_j(c),\qquad
        N_c=\bigcap_l O_l(c).
\]
The set $N_c$ is always null. A \emph{null cut} has a $Y$-name $c$ and a
list of at most $\la$ many $X$-names $H_i$ for Borel null sets. We may
restrict to $G_\delta$ codes. We require $c$ to be unbounded over the
$X$-extension in the sense that no function in it eventually dominates
$c$. For every $X$-name for a Borel probability $\mu$ and all $i,l$ require
\begin{equation}\label{prom}
    Y\Vdash\quad \mu(H_i)=1\ \Longrightarrow\ \mu(O_l(c))=1 .
\end{equation}
Atomic probabilities are included. In the end we will use point masses.
Allowing all probabilities here is useful for preserving the promise when
a full random point is added to both algebras.

\begin{lemma}\label{null}
For any $X$ and list as above there is a null cut with upper algebra
$Y=X*\mathbb C$, where $\mathbb C$ adds a Cohen function. The data persist
under a common full random extension, common product over $D_0\io X$,
and equivariant direct limits with the same list and code. The group fixes
the new factor in the first two operations.
\end{lemma}
\begin{proof}
Use finite strings for $\mathbb C$ and the direct sum of the groups of
finitary permutations of the values in the separate coordinates. Any two
strings can be made compatible by moving one, so $Y^G=X$. The Cohen
function is unbounded over the prefix. Each old compact null set is contained
in some $W_j(c)$ with $j\ge l$, by a dense requirement for each $l$.
Inner regularity of each probability with $\mu(H_i)=1$ gives \eqref{prom}.

For a common random point, in the $X$-extension take a Borel reading
$r\mapsto\mu_r$ of the new probability and put $E=\{r:\mu_r(H_i)=1\}$.
If $E$ has positive measure, take the normalized average $\mu_0$ on $E$.
Then $\mu_0(H_i)=1$ and so $\mu_0(O_l(c))=1$ in the $Y$-extension.
The formula for the average still holds for the new open set, by absoluteness
on a countable clopen algebra and uniqueness of measures. Thus almost every
$r\in E$ satisfies the conclusion. Also random forcing is bounding, by
choosing pointwise bounds with summable error probabilities. This preserves
unboundedness of $c$.

For the common product or a direct limit, write $X',Y'$ for the new algebras.
If \eqref{prom} fails, take a positive condition forcing
\[
            \mu(H_i)=1,\qquad \mu(O_l(c))\le1-\eps
\]
with $\eps>0$ rational and $\mu$ an $X'$-name. In the product case take
a rectangle $y\wedge v$ of this kind with $y\in Y$, $v$ from the new factor
and $y\le\pi_{D_0}v$. At a limit take an early positive $y$ and use its stage
as $X,Y$, putting $v=1$. By rectangles or \eqref{orbit}, respectively, for
all $0<z\le y$ in $Y$,
\begin{equation}\label{piv}
      \pi_{X'}(z\wedge v)=\pi_Xz\wedge v .
\end{equation}

Take a $Y$-generic containing $y$ and consider its $X$-extension. In the
latter the class of $v$ in $X'/X$ is positive and forces $\mu(H_i)=1$.
Let $K$ be the closed set of possible values of $\mu$ below this class in the
Polish space of probabilities. Remove from that space all basic open balls
which the class forces $\mu$ to avoid. The class forces $\mu\in K$.
By absoluteness of nonemptiness of Borel sets, there is already in the
$X$-extension a $\mu_0\in K$ with $\mu_0(H_i)=1$.

In the $Y$-extension choose a clopen $L\subseteq O_l(c)$ with
$\mu_0(L)>1-\eps$, using the old promise. The set $L$ is finite information.
Since the inequality defines an open neighborhood of $\mu_0$, the element
$x'=v\wedge\val{\mu(L)>1-\eps}_{X'}$ has projection in the current $X$-generic.
Shrink $y$ to $z$ deciding $L$, with $z\le\pi_Xx'$ and
$z\Vdash L\subseteq O_l(c)$. Now $\pi_Xz\wedge x'>0$, hence
$z\wedge x'>0$ by \eqref{piv}, a contradiction.

Finally suppose $y\wedge v$ forces $c(n)\le h(n)$ from $n_0$ on for an
$X'$-name $h$. In the $X$-extension below $\pi_Xy$ choose for each
$n\ge n_0$ a possible value $k_n$ of $h(n)$ below the class of $v$.
Then $y$ forces $c(n)\le k_n$ for each $n\ge n_0$. Otherwise use \eqref{piv}
on a strengthening forcing a violation and the condition for the corresponding
value of $h(n)$. This violates old unboundedness. No simultaneous decision
of the $k_n$ by one condition in the quotient is needed.
\end{proof}

\subsection{The sampling lemma}

Let $\Om=\omega\times C$ with mass $2^{-k-1}$ on the $k$th copy of $C$ and
conditional law $m$ there. Call $k$ the key. For a finite index set $E$ put
$\samp YE=Y*\B(\Om^E)$. A single index may stand for its singleton. A
superscript on a Boolean algebra denoting a group means its fixed algebra.

We give here exactly the local facts needed in the construction.
The detailed data of a sampler are defined in Section~\ref{sec:states},
independently of the diagrams. The remaining sections after the forcing
argument prove all parts of the next lemma.

\begin{lemma}[Sampling lemma]\label{sampler}
There are sampling data with specified maps, closed under composition,
having the following properties.
\begin{enumerate}
\item The data include $X\io Y\fa A$ and compatible actions of a countable
group $\GG$ with $X=Y^\GG$. The group also acts by nonsingular Borel
bijections of $\Om$. Put
\[
       B=\starred Y,\qquad U=B^\GG,\qquad Z=B\times_U A ,
\]
where the action on $B$ is diagonal. There is a specified isomorphism
$j:U\to A^\GG$ agreeing on $X$ with the inclusion in $A$.
It is used on the $A$ side of the product. We have
\begin{equation}\label{two}
                       B\fa Z,\qquad A\fa Z .
\end{equation}
Maps on data preserve $X,Y,A$ by complete embeddings, preserve the
actions and $j$ (using the natural embedding on $B$), and preserve states
in the squares for $Y\fa A$.

\item Given $R\fa T$, one can start data with $X=R$, $R\fa Y$,
$A=Y\times_R T$, and $U$ identified with $T$ over $R$. The map $j$ on
$T$ is the coordinate inclusion in $A$. Given a $T$-name $x$ for a point
in $C$, there is a $Y$-name for a continuous $f:C\to C$ with the following
property. In $B$, on key zero with input $(0,b)$, the image of $x$ under
$T\simeq U\io B$ equals $f(b)$. If
\begin{equation}\label{diff}
     R\Vdash (T/R)\times(T/R)\Vdash x_0\ne x_1 ,
\end{equation}
then $Y$ forces $f_*m$ to be atomless.

\item The data extend with the indicated maps under each of the following
operations.
\begin{enumerate}
\item Append the same full random point to $X,Y,A$, fixing it under $\GG$.
\item Form the common product with $W$ over $D_0\io X$, fixing $W$.
\item Replace $(X,Y,A)$ by $(U,B,\starred A)$ and act diagonally on the
added input.
\item Take the completions of the respective unions along a continuous
chain of specified maps.
\end{enumerate}
In particular, applying (c) and then (b) over $U$ with a copy of $A$ gives
\begin{equation}\label{activate}
         X'=A,\qquad Y'=Z,\qquad A'=\starred A\times_U A .
\end{equation}
The old $Y$ maps through $B$. The new action fixes the second factor $A$.

\item Under CH the initial data have a code of size at most $\la$ when
$T$ has size at most $\la$ and carries a strictly positive state.
This bound persists under (a)--(d) starting with data of this size, provided
the new $Y$ carries a strictly positive state, the factor $W$ in (b) has
size at most $\la$, and the chain in (d) has cardinality at most $\la$.
\end{enumerate}
\end{lemma}

The two copies of $Y$ in \eqref{activate} agree on $X$. One is part of the
real random sampling procedure. The other lies below the diagram that will
be inserted. The product identifies the readings of $U$. This distinction
will be essential for keeping old names while realizing a prescribed sample.
\section{Ordered diagrams}\label{sec:diagrams}

Work for now under CH. All diagrams have size at most $\la$. We will
use common products and full random extensions on portions of a diagram.
The pairs of algebras on which states must be preserved are specified by
paths.

\subsection{Objects, maps and limits}

A diagram has a top Boolean algebra $Q$ and a well-ordered list $I$ of marks.
For $s\in I$ there are specified complete inclusions
\[
       X_s\io Y_s\io Q,\qquad Y_r\io X_s\quad (r<s)
\]
compatible in $Q$. There can be gaps between cuts. No continuity in the
order of marks is imposed. A mark is either a null cut or a sampling cut
with the data of Lemma~\ref{sampler}. At a sampling mark $s$ there is also
a child diagram on the algebra $A$ of its sampler, with top $A$ and all its
cuts above the specified copy $Y_s\io A$. Give each mark a rank below $\ka$.
Null marks have rank zero, sampling marks have positive rank, and the rank of
every mark in a child is strictly less than that of its parent. There is no
commutation requirement between the groups at different marks.

A path may keep the whole list and end at $Q$. Alternatively, it may
retain an initial segment up to and including a sampling mark $s$ and
turn there into its child, following the same rule in the child.
Ranks decrease at each turn, so paths turn only finitely many times.
Write $H$ for the top where a path stops. Require for every path
\begin{equation}\label{paths}
         \two\fa H,\qquad Y_r\fa H\quad\text{for every retained mark }r .
\end{equation}
In particular, for $r<t$ on a path, $Y_r\fa X_t$ and $Y_r\fa Y_t$ by
restriction. We do not require $X_t\fa Y_t$.

An arrow embeds the old top completely in the new top, preserving the
order of old marks. It preserves their kinds and ranks, the list and code
of each null cut, and all local data by the specified maps. At a sampling
mark the child is mapped recursively, with its list fixed position by
position. New marks can be inserted only in the outermost list.
All the specified inclusions commute. For each old path the corresponding
new path takes precisely the same turns. We require the squares on every
pair in \eqref{paths} to preserve states. The requirement for the pair with
left member $\two$ uses the identity on $\two$. These arrows compose.

\begin{prop}\label{dl}
Consider a continuous chain of cardinality at most $\la$ with coherent arrows.
Assume the outer lists embed in a common well-order so that all chain arrows
act by inclusion on these lists. Then the chain has a direct limit diagram
and compatible arrows into it. Use the union of the lists and the completions of the unions of the
algebras.
\end{prop}
\begin{proof}
For each path, all its turns are present from some stage on. Its endpoint
is thus obtained on a tail of the chain. For each retained mark pass to a
further tail containing the mark. Lemma~\ref{limits} gives \eqref{paths}
and the required squares. The inclusions of $Y_s$ in the endpoints follow
from correctness. The inclusion of $X_s$ in $Y_s$ follows from \eqref{orbit}.
For $r<s$ the inclusion of $Y_r$ in $X_s$ follows by restricting the common
endpoint since both inclusions into that endpoint are complete. Apply
Lemma~\ref{null} and the direct limit clause of Lemma~\ref{sampler}.
The datum $Y_s\io A$ of the latter is the same as the one used for the
path turning at $s$ and ending at the top of the child. All the specified
embeddings therefore agree.

Each endpoint has a strictly positive state and is ccc. A ccc algebra with
a dense set of size $\le\la$ has completion of size at most
$\la^{\aleph_0}=\la$. The same size bound applies to the local codes.
There are only $\la$ or fewer marks, counting descendants, since they have
finite addresses.
\end{proof}

\subsection{Changing a common base}

We can truncate to an initial segment and take any $L\io Q$ containing
the retained $Y_r$ as the new top, keeping their children unchanged.
The path requirements hold by restriction. If a diagram maps to the old
one with its marks retained and its top mapping into $L$, this arrow restricts
to the truncation. The only affected path ends at the outer top, and the
shrinking clause of Lemma~\ref{rules} applies.

By a base $D_0$ for a final segment we mean an algebra contained in all its
cuts and its top, with consistent inclusions. For an empty segment only
the top inclusion is required. The operations on a segment extend to all
its descendants. When a base is also required to satisfy $D_0\fa H$ for
the endpoints above it, this will be stated explicitly.

\begin{lemma}\label{moves}
The following operations on a diagram give arrows.
\begin{enumerate}
\item Append one full random point to the whole diagram, fixing it under all
the old actions. A key with positive weights can be chosen first.
\item Let $D_0\io W$ with $|W|\le\la$. Take the common product with $W$
over the base $D_0$, with all old actions fixing $W$. Here assume that each affected path endpoint $H$ forces the old
partial order $W/D_0$ to carry a strictly positive state. It suffices that
$D_0\fa W$.
\item Adjoin a null cut above the whole diagram, for any given list of at most
$\la$ names for Borel null sets at the old top.
\end{enumerate}
The first two operations also work on a final segment if earlier marks are
kept below its base.
\end{lemma}
\begin{proof}
In the first two cases an affected endpoint $H$ extends to $H'$ with
$H\fa H'$, using the random measure or \eqref{factor}. This proves
preservation for absolute states and for earlier unchanged lower algebras
by Lemma~\ref{rules}. Within the affected segment use the common random or
product square of that lemma for every $Y_r$ and endpoint. In particular all
the new algebras on the paths carry strictly positive states by restriction.
The local data are provided by Lemmas~\ref{null} and~\ref{sampler}. The new
algebras have dense presentations of size at most $\la$ by the random or
rectangle descriptions. By ccc and CH the completions still have size at most $\la$.
In part 3 the new forcing over the old top has a countable dense set, so
a positive weighted mixture of ultrafilters through its members gives a
strictly positive state. Use Lemma~\ref{null} and the fixed lower algebra
case of Lemma~\ref{rules}.
\end{proof}

\subsection{Installing a sampler and keeping a copy of the petal}

Suppose we are given a prefix diagram with top $R$ and a diagram with top
$T$ continuing the same prefix by a list $J$, the petal. Suppose $R$ is a
base of the petal, with $R\fa H$ for $H=T$ and for all endpoints obtained
by turning in the petal. Adjoin a new sampling mark $s$ to the prefix using
part 2 of Lemma~\ref{sampler}, with
\[
              X_s=R,\qquad A=Y_s\times_R T .
\]
Take $Y_s$ as the new top. For its child use the petal $J$ with all its
data multiplied by $Y_s$ over $R$. This is allowed by $R\fa Y_s$.
Each path turning at $s$ has endpoint $Y_s\times_R H$ for one of the
specified $H$, so $Y_s\fa Y_s\times_R H$. Earlier marks satisfy their
requirements by transitivity. Take the rank of $s$ above all ranks in $J$,
still below $\ka$. The prefix maps to the resulting diagram.

For a sampling mark $s$ in any diagram define its \emph{replacement diagram}
$L_s$. Keep all outer marks strictly before $s$, then put the list of its
child in place of $s$, with all descendants, and stop with top $A$. Here
$Y_s$ is in the gap between the earlier marks and the child. Paths ending
at $A$ or turning in the child come from paths turning at $s$ by erasing
that mark. Thus $L_s$ is a diagram. An arrow preserving $s$ induces an
arrow of replacement diagrams by the very same path squares.

\begin{lemma}\label{track}
At installation the given $T$-diagram has an arrow into $L_s$, and hence
one into every later $L_s$ along any arrows. For each $t\in T$ there is
$u_t\in U$ such that its reading $j(u_t)$ in $A$ is the image of $t$,
and its reading in $B$ is the original sample of $t$.
\end{lemma}
\begin{proof}
At birth a path ending at $T$ or turning in $J$ changes its endpoint
$H$ to $H\times_R Y_s$. In the petal the lower algebras are multiplied
by the same factor. In the prefix and for the absolute requirement
the lower algebra is fixed and $H\fa H\times_R Y_s$. Earlier turns are
unchanged. This gives the arrow by Lemma~\ref{moves}. The two readings
come from $U\simeq T$ at birth. They persist since all sampler maps
preserve $j$ and use the natural embedding on full random extensions.
\end{proof}

\subsection{Inserting a petal below an existing mark}

\begin{theorem}\label{insert}
Let $s$ be a sampling mark of a diagram with top $Q$.
It is possible to insert a copy of the entire child list $J$ after all the
old marks below $s$ and before $s$. Write
\[
       Y=Y_s,\qquad B=\starred Y,\qquad U=B^\GG,\qquad Z=B\times_U A .
\]
The new top can be taken to be
\begin{equation}\label{newtop}
        Q'=\starred Q\times_B Z \simeq\starred Q\times_U A .
\end{equation}
The original diagram and $L_s$ both map to the resulting diagram, through
$\starred Q$ and $A$ respectively. The maps agree on $X_s$ and on earlier
data.
\end{theorem}
\begin{proof}
The isomorphism follows by factoring the product in the $U$-extension
through $B/U$. The relevant complete embeddings are
\[
 \begin{array}{ccccc}
 &&Q'&&\\[-2pt]
 &\nearrow&&\nwarrow&\\[-2pt]
 \starred Q&&&&Z\\[-2pt]
 &\nwarrow&&\nearrow&\uparrow\\[-2pt]
 &&B&&A\\[-2pt]
 &&\uparrow&&\nearrow\\[-2pt]
 &&U&&
 \end{array}
\]
We describe the cuts and then check all path requirements.

\key{Before $s$}
Keep the old marks strictly before $s$ unchanged. Follow them by the
actual list $J$ from $L_s$, with its data. Set $X_s'=A$.

\key{At $s$}
Use \eqref{activate}, so $Y_s'=Z$. For the child retained for future use
append the input $*$ to all the old child data and then multiply by $A$
over $U$. This is possible since, after adjoining the input, every cut of
this child is above $B$. The old groups of these child marks fix both the
input and the added factor. The group at $s$ acts diagonally on $B$ and
fixes $A$. These actions need not commute.

\key{After $s$}
For all later cuts, their descendants and the old top replace an algebra
$H$ by
\[
                      H'=\starred H\times_B Z .
\]
The groups at these later cuts fix the new input and factor. This expression
also applies within the child retained at $s$, by the same isomorphism as
in \eqref{newtop}. In particular the two occurrences of the list $J$ are
treated separately.

\key{Paths}
By \eqref{two} we have $B\fa Z$ and $A\fa Z$. Thus $Z$ carries a strictly
positive state. As $|B|,|A|\le\la$, dense rectangles, ccc and CH give $|Z|\le\la$.
For the product over $U$ in the retained child, every affected $\starred H$
contains $B$. The $B$-extension supplies a strictly positive state on the
old order $A/U$ by $B\fa Z$. This state extends to the recompletion in
the $\starred H$-extension, as needed in Lemma~\ref{moves}. For an old path passing
through $s$ its new endpoint satisfies $H\fa\starred H\fa H'$. For each
retained old mark at or after $s$, including marks in the child, the lower
algebra $Y_r$ and the endpoint undergo the same random extension and common
product over $B$. Thus the squares preserve states. At $s$ itself the
square has lower map $Y_s\to B\to Z$. For earlier marks and the absolute
requirement, keep the lower algebra fixed and use $H\fa H'$. Paths turning
earlier are unchanged. This proves the arrow from the old diagram, using
\eqref{activate} for the local data at $s$.

For a newly inserted mark, a path turning in the inserted list is already a
path of $L_s$. Otherwise the new endpoint is above $Z$ with
$Z\fa H'$, since $Y_s\fa H$ gives $B\fa\starred H$ and we can take the
common product with $Z$ over $B$. Hence $A\fa Z\fa H'$ and transitivity
gives \eqref{paths} for the inserted marks. In particular $A\fa Q'$,
so the path in $L_s$ ending at its top has a state preserving square
for every old lower algebra. All other paths of $L_s$ are unchanged.
This proves the second arrow. Agreement on $X_s$ follows from $j$ on $X_s$.
\end{proof}

The use of $\starred Q$ allows any positive random event in the current
$Q$-extension to be imposed on the input, including one depending on the
part of the diagram above $s$.

\subsection{A common base for two isomorphic petals}

\begin{lemma}\label{copy}
Suppose a nonempty petal starts with the mark $s_0$. Set $R=X_{s_0}$,
$W=Y_{s_0}$ and let $T$ be the old top. We can enlarge the diagram,
with an arrow from the old diagram, so that the prefix marks are unchanged
and the new base $R^\sharp$ satisfies $R^\sharp\fa H^\sharp$ for the new top
and all endpoints turning in the petal.
\end{lemma}
\begin{proof}
Take for $R^\sharp$ an extra copy of $W$ over $R$. Put
$T^\sharp=T\times_R R^\sharp$ and take this same common product on all
the data of the petal, including descendants.

The old order $W/R$ has a strictly positive state in an extension containing
one generic for it. In the $R$-extension the join of the translates of each
positive old class is one, by $R=W^{G_{s_0}}$ and \eqref{orbit}.
In detail, if $\pi_R w$ belongs to the generic, the old join of the $gw$
has class one, and their classes are predense below it. Indeed, for $v$ also positive in the quotient, the ground model join
$\pi_Rv\wedge\pi_Rw=\bigvee_{g\in G_{s_0}}\pi_R(v\wedge gw)$ belongs to the
$R$-generic. Some term of this join belongs to that generic.
One generic and its countably many translates thus give ultrafilters hitting
all positive old classes. Their mixture with strictly positive weights extends
to a strictly positive state on the completion. It continues to do so for
the old order in any further extension.

Every endpoint $H$ being enlarged has $W\io H$. It therefore forces the
extra factor $R^\sharp/R$ to have such a state. Lemma~\ref{moves} applies
and gives the old arrow. In the reverse order $R^\sharp$ itself supplies
one generic for $W/R$, so $R^\sharp\fa W\times_R R^\sharp$.
Now $W\fa H$ and the common product give
$R^\sharp\fa H\times_R R^\sharp$. Truncation gives a prefix diagram
with top $R^\sharp$. This argument avoids assuming $R\fa W$.
\end{proof}

\begin{cor}\label{combine}
Two isomorphic diagrams sharing a prefix and having successively ordered
petals can be combined, with arrows from both. For nonempty petals, using
the same $R^\sharp$ in Lemma~\ref{copy}, one can take top
\[
                    T_0^\sharp\times_{R^\sharp}T_1^\sharp .
\]
\end{cor}
\begin{proof}
Keep the prefix and first enlarged petal. Multiply the second enlarged petal
by $T_0^\sharp$ over $R^\sharp$. In the second petal all relative squares
are common products. For each unchanged lower algebra of the prefix or
first petal use the extension of the old top by a factor carrying a strictly
positive state. For paths turning within the second petal and a lower algebra
in the first petal, go first to $T_0^\sharp$ and then add the appropriate
second endpoint over $R^\sharp$. Lemma~\ref{copy} gives the required states
on both sides. Paths turning in the prefix or first petal are unchanged.
For empty petals identify the two diagrams.
\end{proof}

\section{The preparation and the forcing extension}\label{sec:prep}

Start from GCH, as permitted by the relative consistency theorem for the
constructible universe. Add $\la$ Cohen functions $g_\al\in\omega^\omega$
by finite conditions and call the resulting model $V$. By ccc and counting
names for this forcing of size $\la$ we still have
\[
 2^{\aleph_0}=\la,\qquad 2^\la=\ka,\qquad 2^\ka=\chi,\qquad
 \ka^\la=\ka,\qquad \chi^\la=\chi .
\]
In $V$ we define the preparation $\D$.

\subsection{Conditions and capture}

A condition $d$ is a diagram with top $Q_d$, with the following decorations.
\begin{enumerate}
\item The list $I_d\subseteq\chi$ of outer marks has the ordinal ordering.
There is a set $S_d\subseteq\chi$ of tags and a surjection $a_d:S_d\to Q_d$
such that
\begin{equation}\label{tags}
       \xi\in S_d,\ s\in I_d,\ \xi<s
                    \quad\Longrightarrow\quad a_d(\xi)\in X_s .
\end{equation}
Different tags can name the same element. The two roles of an ordinal
as tag and as mark are separate.
\item For a set $J_d\subseteq\ka$ specify $Q_d$-names $r_i\in C$, $i\in J_d$,
called guards. Their bit values must belong to every $X_s$.
\end{enumerate}
All three sets have size at most $\la$. Apart from the indicated ordinal
positions the data are taken up to isomorphism, using structures of size
at most $\la$. For instance, a name for a state on an old algebra is coded
by real names for its values, one for each element. The trivial algebra
with no marks or guards and tags for its two elements gives a condition.
One may adjoin a weakest condition.

Put $d'\le d$ if there is an arrow preserving the actual old ordinal
positions, old tag values and guard names. This is a preorder. The map
on tops is unique because the tagging map is onto. Auxiliary maps need
not be unique. After any diagram operation put new tags for all untagged
elements above every ordinal already used. An unused $i<\ka$ may be
added by appending one full random point to the whole diagram, taking
that point as $r_i$ and fixing it under all old actions. Thus occurrence
of each guard is dense. We can also introduce a null mark arbitrarily
high above the old support for any given list of at most $\la$ null codes
at the current top.

\begin{lemma}\label{prep}
The preparation $\D$ is $<\ka$-distributive, has size at most $\chi$,
and is $\chi$-cc. If $G$ is $\D$-generic then in $V[G]$ any at most $\la$
members of $G$ have a common strengthening in $G$.
\end{lemma}
\begin{proof}
Meet a list of at most $\la$ open dense sets successively. At successors choose
an actual arrow and its composites with earlier arrows. At every intermediate
limit and at the end use Proposition~\ref{dl} and supply fresh tags.
Any two old positions occurred together at a stage so \eqref{tags} persists,
as do the guard requirements. This proves distributivity. Only chains
with arrows chosen coherently during the construction are used.

Given a name for a sequence of at most $\la$ conditions belonging to $G$,
decide their ground model values one by one and at each step strengthen
below the decided condition. This is possible below a condition forcing
membership in the generic. The endpoint of the continuous construction
forces that it belongs to the generic and is a common strengthening of
all the members. This is dense below any starting condition forcing the
hypothesis.

There are at most $2^\la=\ka$ abstract codes, so $|\D|\le\chi$. Given
$\chi$ conditions thin the supports $I_d\cup S_d$ to a $\Delta$-system of
size $\chi$ with the root first and the petals successively separated.
For clarity, enumerate the supports $D_\al$ for $\al<\chi$. On the stationary
set of ordinals of cofinality $\ka$, $D_\al\cap\al$ is bounded in $\al$.
Press down to a common bound. There are at most $\ka^\la=\ka$ choices
below it, so we can fix $D_\al\cap\al$ and keep $\chi$ indices. Recursively
pick the next index above all earlier chosen supports. Thin further to the
same $J_d$, the same role of each position and isomorphic diagrams with all
decorations under the order isomorphisms. There are only $\ka$ possibilities
for the set of guard indices. We can include any specified countable list
of additional Boolean values in the isomorphism data.

If there are no marks in the petals, identify the two diagrams and combine
the tags. Otherwise all common tags and all guards lie in $R=X_{s_0}$, where
$s_0$ is the first petal mark. Use Corollary~\ref{combine} to combine two
diagrams. The first petal's tags are below the second petal's marks, and their
images are in the first enlarged top which lies below every cut of the second.
The second petal's tags are above the first petal's marks. The two images of
the common tags and guards agree on $R$. Supplying the remaining tags gives
a common strengthening. This proves the chain condition.
\end{proof}

In $V[G]$ let $P$ be the completion of the directed union of the tops.
Composites agree by uniqueness of maps on tops. Each $Q_d$, $d\in G$,
embeds completely since its maximal antichains are predense in every
common strengthening. The old algebras have not acquired new subsets in
the preparation, by distributivity and their size. If $P$ were not ccc, take
$\la$ incompatible elements in the dense union and capture their diagrams
in one member of $G$ by Lemma~\ref{prep}. This contradicts ccc of its top.

Consequently each $P$-element is the join of countably many tagged elements.
Each real name may be read with countably many tags. At most $\la$ real
names and Boolean conditions may simultaneously be read in one $Q_d$, and
one may require $d$ to extend any specified at most $\la$ members of $G$.
The sequence of Boolean readings in this small algebra is in $V$, by
distributivity. Equivalently, in the preparation we can densely fix an actual
diagram and such readings. If the chosen tags of a name are all below a
mark $s$, then in a diagram capturing both the tags and the mark it is an
$X_s$-name by \eqref{tags} and completeness.

The preparation preserves cardinals and the indicated regularities by
distributivity through length $\la$ and $\chi$-cc. The last forcing is ccc.
We now compute the invariants in the single extension $V[G][G_P]$.

\subsection{The continuum and small sets}

\begin{prop}\label{d}
We have $\frd=\frc=\chi$.
\end{prop}
\begin{proof}
The dense union has size at most $\chi$ and the preparation adds no
countable sequences of ordinals. Thus $\frc\le\chi$ by counting names.
In $V[G]$, a list of at most $\ka$ names for functions uses tags bounded
below $\chi$. Take one null mark $s$ above the bound. For each function
separately capture its tags and $s$ in a common diagram. The function
is then read in $X_s$, so the same $c$ of the mark is not eventually
dominated by that function. The statement persists by complete embeddings.
One can fill names outside any given positive condition with default
functions. This rules out all dominating families of size at most $\ka$.
\end{proof}

\begin{prop}\label{S}
We have $\non(\Null)=\ka$ and \eqref{small}.
\end{prop}
\begin{proof}
Given a name for a compact set and a final condition guaranteeing positive
measure, strengthen the preparation condition so as to read both at one
top. Add a fresh guard $r_i$. It is fully random after that whole top,
so one can strengthen the final condition to put $r_i$ in the compact
set. This positive element and the Borel membership judgment persist
by complete embeddings. This is density in $\D*P$, so the set of $\ka$
guards meets every positive compact set and has full outer measure.
Conversely any $\la$ point names can be captured together and a subsequent
Cohen cut covers all of them with one null set, since their singletons
are old compact null sets.

For \eqref{small} take Borel null hulls for the given null sets. In $V[G]$
use names for the points and null codes, filling in defaults off the
condition under consideration. The at most $\ka$ point names have tags
bounded by some $\beta<\chi$. Read the list of null codes together in a
$Q_d$ as a ground model list of names. By completeness and absoluteness
for Borel codes $Q_d$ forces them to be null codes. For this $d$, list,
and ordinal $\beta$ it is dense below $d$ to have a null mark $s>\beta$
promising the list. All these parameters are in $V$, so the current
generic contains such a mark.

For each point name separately capture its tags and $s$ together.
It is now an $X_s$-name. Apply \eqref{prom} to its point mass. Membership
in any listed $H_i$ implies membership in every $O_l(c)$, hence in $N_c$.
The implication persists to the final forcing. This gives the single Borel
null set required, without needing to capture $\ka$ points together.
\end{proof}

\key{No Cohen real over an enlarged lower algebra}
In $V[G]$ fix any outer mark $s$ occurring in $G$. Let $X_s^\infty$ be
the union in $P$ of the images of $X_s$ from all $d\in G$ containing $s$.
This is a complete subalgebra. Indeed, ccc reduces an arbitrary join
in $P$ to a countable subjoin, and Lemma~\ref{prep} puts countably many
sources into one common strengthening. Every guard can be read in
$X_s^\infty$. Thus the final extension contains no Cohen function $c$
over the extension by $X_s^\infty$. Its null set $N_c$ would cover every
point of that intermediate model, including the entire guard set of full
outer measure. A null cut starts with Cohen forcing. As the lower algebra
grows, the properties retained are the stated promise and unboundedness.

\subsection{Ordinary additivity}

\begin{prop}\label{addN}
There are $\la$ Borel null sets whose union has full outer measure.
Moreover $\cof(\Null)=\chi$.
\end{prop}
\begin{proof}
Set $h(n)=(n+1)^2 2^{n+1}$. A slalom of width $h$ has
$\varphi(n)\subseteq\omega$ and $|\varphi(n)|\le h(n)$. In $V[G]$ read a
$P$-name for such a slalom in a small top $Q_d$. In $V$ choose a strictly
positive state $\sigma$ on $Q_d$ and set
\[
        D_k(n)=\{j:\sigma(\val{j\in\dot\varphi(n)})\ge 1/k\},
                      \qquad k\ge1.
\]
Finite additivity gives $|D_k(n)|\le kh(n)$ by summing over any finite
set of indices. This array is a real in $V$ and depends on only countably
many of the initial Cohen coordinates. Choose $g_\al$ at an unused
coordinate. For every $k$ it avoids $D_k(n)$ infinitely often. If a positive
condition of $Q_d$ forced capture from a fixed index on, choose $1/k$ smaller
than its state value to get a contradiction. Completeness transfers the
conclusion to $P$. Thus no single slalom of this width eventually captures
all the original functions.

For the localization characterization of additivity due to
Bartoszy\'nski, see \cite[Theorem~2.4]{CM}. We give a direct construction
of the null sets, since we also need their union to have full outer measure. For $n\ge1$ and $k<\omega$ use pairwise
disjoint blocks of $n$ coordinates, and let $E_{n,k}$ say that the
corresponding block is all zeros. Put
\[
                H_f=\limsup_{n\to\infty}E_{n,f(n)} .
\]
Each $H_f$ is Borel null since $\sum_n2^{-n}<\infty$. Enumerate all
binary strings by $s_i$. For a positive compact $K$ let
\[
 S_K(n)=\{k:\exists i<n\
      (m(K\cap[s_i])>2^{-n}\ \text{and}\ m(K\cap[s_i]\cap E_{n,k})=0)\}.
\]
For a fixed $i$ and $l$ such values of $k$, independence gives
$2^{-n}<(1-2^{-n})^l\le e^{-l2^{-n}}$. Hence $|S_K(n)|\le h(n)$.

If $f$ avoids this slalom infinitely often then $K\cap H_f\ne\varnothing$.
Starting with the empty string, given a cylinder meeting $K$ in positive
measure, take a later avoidance index $n$ large enough to include its string
among the first $n$ strings and to make $2^{-n}$ smaller than the intersection
measure. Intersecting also with $E_{n,f(n)}$ leaves positive measure. Take
a longer subcylinder contained in that event and still meeting $K$ in
positive measure. Nested compactness now gives the desired point. Hence
$\bigcup_{\al<\la}H_{g_\al}$ meets every positive compact set.

For a cofinal family of null sets, take Borel null hulls and choose a positive
compact $K$ in the complement of each hull. The functions
$n\mapsto\max(S_K(n)\cup\{0\})$ dominate, since a hull containing $H_f$
must give a slalom eventually capturing $f$. Thus $\cof(\Null)\ge\frd=\chi$
and there are only $\chi$ Borel codes.
\end{proof}

\subsection{One probability testing a large family}

\begin{prop}\label{L}
The final extension satisfies \eqref{large}.
\end{prop}
\begin{proof}
Fix a preparation condition $d_0$ and names $(\dot x_\al:\al<\chi)$
such that $d_0$ forces that the unit of $P$ forces them to be pairwise
distinct points. If this was originally required only below a positive
$P$-condition, mix another sequence of $\chi$ distinct points on its
complement, using Proposition~\ref{d}. At the end restrict back to the
original condition.

\key{A template of distinct points}
Choose $d_\al'\le d_0$ for each $\al$ reading the bits of $\dot x_\al$
at its top. Use the thinning in Lemma~\ref{prep}, including these bits
in the isomorphism data. All the explicit ordinal positions of $d_0$ are
in the common root. If the petals have no marks, identifying two diagrams
would make the two point names equal on a common strengthening. Thus
there is a first petal mark. Take the common $R=X_{s_0}$ in the template,
and form $R^\sharp$ and $T^\sharp$ by Lemma~\ref{copy}. Let $x$ be the
resulting template name. Then
\begin{equation}\label{diffreal}
 R^\sharp\Vdash\quad
       (T^\sharp/R^\sharp)\times(T^\sharp/R^\sharp)\Vdash x_0\ne x_1 .
\end{equation}
Indeed the relative product is exactly the top in Corollary~\ref{combine}
for any two petals. Any nonzero Boolean value of equality there would be
nonzero in the final algebra below the combined condition, contrary to
the choice of $d_0$.

We can use the common prefix with top $R^\sharp$ as an extension of $d_0$.
Every element of the top of $d_0$ has a common tag, so its image is in $R$.
Truncate the composite arrow from $d_0$ through a petal to the enlarged
diagram. Keep all common tags and guards. There is no need for a separate
arrow from the prefix with top $R$ to the one with top $R^\sharp$.

\key{Fixing the probability}
Take $\ka$ successively separated petals. Let $D$ be their original index
set and $\delta$ the supremum of their noncommon ordinal positions.
Then $\delta<\chi$, $\operatorname{cf}(\delta)=\ka$, and each selected
petal is strictly below $\delta$. Install at $\delta$ the sampler over
$R^\sharp$ with template $T^\sharp$ and its petal as in Section~\ref{sec:diagrams}.
Use tags above $\delta$ for all remaining elements of the prefix and
new top. This gives $e\le d_0$. Put $\nu=f_*m$ using the continuous function
for $x$ from Lemma~\ref{sampler}. It is atomless by \eqref{diffreal}.
This property of the code persists under further complete embeddings.

\key{Testing all later positive compact sets}
Below $e$ take any preparation condition, any final positive condition and
a name $\dot K$ it forces to be compact of positive $\nu$-measure. Strengthen
the preparation condition to $d$ reading the final condition $q$ and compact
name at $Q_d$. Fix an actual arrow from $e$ to $d$. By Lemma~\ref{track}
the replacement diagram $L_\delta$ still has an image of $T^\sharp$.

All tags and marks of $d$ below $\delta$ are bounded there, since $d$ uses
at most $\la$ of them. Pick $\al\in D$ whose petal has all noncommon
positions above this bound. Insert one copy just before $\delta$ by
Theorem~\ref{insert}, using the actual mark ordinals of the chosen petal.
The old diagram arrow extends $d$, while the arrow through $L_\delta$
extends $d_\al'$. For the decorations, the common tags and guards belonged
to the original $R$, and still have their images in the current $X_\delta$,
where the two arrows agree. All the old low tags occur before the newly
inserted marks and their values are in $X_\delta$, below these marks.
The new petal's tags satisfy their internal restrictions by the template
arrow, and their values are all in the new $X_\delta$. They therefore satisfy
the restrictions for $\delta$ and all later marks. The noncommon positions
are fresh, so the remaining tags can be supplied above all used positions.
This is an actual common strengthening.

In $\starred{Q_d}$ take $q$, specify input $(0,b)$ and require
$b\in f^{-1}(\dot K)$. This has a nonzero Boolean value since
$q\Vdash_{Q_d}m(f^{-1}(\dot K))>0$. By \eqref{newtop} it remains nonzero.
The image of the petal name and the sample agree on $U$ by
Lemma~\ref{track}. Hence this condition forces
\[
                       \dot x_\al=f(b)\in\dot K .
\]
The fixed objects are $e,D,f,\nu$. Only the petal and the inserted input
need depend on the test. This density below arbitrary two-step conditions
shows that $e$ forces $\{\dot x_\al:\al\in D\}$ to meet every positive
$\nu$-measure compact set. Inner regularity gives outer measure one.
Such an $e$ was obtained below an arbitrary $d_0$.
\end{proof}

By Propositions~\ref{d}--\ref{L} and Lemma~\ref{reduction}, this proves the
main theorem subject only to Lemma~\ref{sampler}. In particular the use of
\eqref{small} takes place after the last forcing and applies to the images
of newly given null hulls under a newly given isomorphism.

The argument with strictly positive states is local to the small diagrams.
The upper bound in \cite[Theorems 5.17 and 5.18]{Goto} concerns goodness and
a specified long finite support iteration. Here $P$ was obtained from a
directed family. The construction supplies no such iteration exhausting
$P$ with finite support at every limit.

\section{Sampling a forcing by a forest}\label{sec:forest}

We begin the proof of Lemma~\ref{sampler}. On $\Om=\omega\times C$
write $m_\Om$ for the probability with key weights $2^{-k-1}$ and $m_0$
for the measure giving mass one to each key. These measures have the same
null sets. A cylinder specifies a key and a finite binary prefix. A region
will be a finite union of cylinders. Relative probabilities within regions
will use $m_0$ normalized there.

Let $\GG$ be the countable group of finite prefix replacements. Partition
a region into cylinders in two ways and biject the pieces. On each source
piece replace the key and prefix by the target key and prefix, retaining the
tail. Fix the complement of the region. The changes in length are unrestricted.
These maps are nonsingular in both directions, and a single replacement
preserves normalized probabilities on its source and target pieces.
Write $\GG(L)$ for the subgroup supported in $L$.

For any $\GG$-algebra $Y$ act diagonally on $\samp YE=Y*\B(\Om^E)$ using
the same replacement on every input. We set $\samp Y\varnothing=Y$.
A ground model spatial event $D$ is sent to $g[D]$. In general first apply the
algebra automorphism to a section name and then take its spatial image
under $g$. In particular if $p$ is invariant with section $K$ and
$q\Vdash\eta(K)>a$ for a fixed distribution $\eta$ absolutely continuous
with respect to the input law, then
\begin{equation}\label{push}
                 gq\Vdash (g_*\eta)(K)>a .
\end{equation}

\subsection{The finite conditions}

Take a forcing $T$ presented by a dense partial order with a largest
condition. A condition of $S(T)$ uses finitely many keys. At each used key
it gives a binary level and assigns a $T$-label to every string at that
level. On going to a deeper level, every descendant strengthens its
ancestor. New keys may be added. A key not mentioned has the largest
label at its root. Use the same notation for the completion.

We may equivalently use finite cylinder partitions, by passing to common
levels. Splitting a cylinder and repeating its label gives the same Boolean
value, since every extension of the original condition is compatible with
this refinement. In particular a finite partition of one key gives a
decomposition into the forcing product of the subtrees there. The whole
forest is the finite support product over the keys. Write $[D:t]$ for
the condition assigning $t$ throughout one cylinder $D$.

The action of $\GG$ on the forest moves labelled subtrees, defined after
subdividing to match the replacements. On the dense presentations respecting
the two partitions this gives inverse isomorphisms. Any cylinder can be
moved to any other by a single replacement on the source, using an auxiliary
key if they overlap. Also, with one cylinder fixed pointwise, any finite
family of requirements off it can be moved to fresh keys.

In the forest extension let $F(b)$ denote the filter read along $b\in\Om$.
A label $t$ belongs to $F(b)$ if some cylinder containing $b$ has been
assigned a label below $t$. For each old $t$ one may densely decide
membership slot by slot at a whole level on any given key, by strengthening
below $t$ or to incompatibility with it. Membership is therefore clopen on
each key. For each old open dense subset of $T$ one may likewise hit it on
a whole level. In $\samp{S(T)}p$ this gives a complete embedding of $T$
by $F(b_p)$, with injectivity because any positive condition may be assigned
to one whole key.

\begin{lemma}\label{forest}
For every finite $E$, simultaneous sampling gives a complete embedding of
the forcing product $T^E$ into $\samp{S(T)}E$, and
\[
                     \big(\samp{S(T)}E\big)^\GG=T^E
\]
under that embedding. The sampling map still gives a complete embedding
after restricting to any fixed choice of keys.
\end{lemma}
\begin{proof}
Moving the forest and all inputs together preserves sample values. With
no inputs the fixed algebra is trivial since two finite conditions can
be made compatible by moving the used keys of one away from the other.

\key{One input}
Take a positive fixed event $p$ with section $K$. Some finite forest
condition $q$ forces that $K$ has relative mass $>a$ on one key, for a
rational $a>0$. Let that key's terminal cylinders in $q$ be $D_i$ with
labels $t_i$. At least one of these satisfies
\begin{equation}\label{single}
            [D_i:t_i]\Vdash m_0(K\mid D_i)\ge a .
\end{equation}
Otherwise for each $i$ take a finite forest extension of the single
requirement $[D_i:t_i]$ forcing relative mass $<a$. Keep its subtree
on $D_i$ and move all its other requirements to fresh keys, disjoint
for the different $i$ and avoiding $q$. The move fixes $D_i$ pointwise,
so by \eqref{push} it preserves the forced upper bound. All the resulting
conditions have a common strengthening with $q$. This forces mass less
than $a$ on the whole key, a contradiction.

For $t=t_i$ as in \eqref{single}, move $D_i$ to an arbitrary cylinder
$D$. Normalization on a single piece gives
$[D:t]\Vdash m_0(K\mid D)\ge a$. The condition $[D:t]$ implies the
corresponding requirement on every subcylinder of $D$. By the dyadic
density theorem it forces $K$ conull on $D$. Consequently
\[
 \val{t\in F(b)}=
      \bigvee_D \big([D:t]\wedge\val{b\in D}\big)\le p .
\]
Every positive invariant event has a positive element of the image below
it. Since the image is complete this proves equality. The simultaneous
move off the $D_i$ in \eqref{single} is what allows us to keep the
original terminal level there.

\key{Several inputs}
For nonempty $E$ partition the keys into $|E|$ countably infinite blocks
and restrict to the box where each input is in its assigned block.
Use the subgroup acting independently within the blocks. The forest
splits into the finite ordinary product of the block forests.
Force first with the other forests, then with the first forest and its
input, then with all remaining random inputs. The order used here first permutes the forest factors in the ordinary product,
then uses Fubini on the final full random inputs. No forest is moved across
a full random input.

In the extension by the other forests, the first forest is still presented
by the same finite conditions with labels in the old partial order $T$.
By the one-input result and \eqref{fixedrandom}, the fixed algebra for the
first block is obtained by replacing that forest and its input by $T$
and then adjoining the remaining full random inputs. This identification
preserves the actions of the other blocks. In particular the nonrandom
part is the product of the other forests with $T$, since an old partial
order is used for the labels. Repeating over the blocks gives $T^E$ on
the box, with the indicated complete embedding.

Except for a null collision set the inputs are distinct. Group images of
this box cover all distinct tuples, by separating the points in small
cylinders and moving them to their assigned blocks. There are countably
many such images. Every old maximal antichain is therefore met globally,
and injectivity follows already on the box. An invariant element agreeing
there with a $T^E$ value agrees with the same value on each moved box.
This proves equality globally. With the keys prescribed the old antichains
are still met, and every positive rectangle can be realized on disjoint
small cylinders in those keys. This proves the last assertion.
\end{proof}

\begin{lemma}\label{stateforest}
If $T$ carries a strictly positive state, so does $S(T)$.
\end{lemma}
\begin{proof}
Fix a format consisting of finitely many keys and the terminal depths on
them. Take one copy of $T$ for each slot of this format. In the forcing
product extension the conditions of this format whose labels belong to
the respective coordinate generics form a centered family in the forest.
Indeed, finitely many demands in each slot have a common strengthening.
Extend this family to an ultrafilter on the old forest algebra. Integrate
the truth values of membership in the ultrafilter against a strictly
positive state on the finite product. Every condition of the given format
belongs to the ultrafilter on a positive rectangle and hence has strictly
positive integral. Mix the states for countably many formats with positive
weights and use density of the finite conditions.
\end{proof}

In particular, in an $R$-extension with $R\fa T$, let the labels be from
$T/R$ and use $Y=R*S(T/R)$. Then $R\fa Y$. A name $x$ for a real at $T$
gives a continuous reading on key zero. For each bit a whole finite level
can be made to decide the bit. The resulting clopen decisions define a
continuous $f$ on all of $C$. On key zero $f(b)$ is the sample of $x$.
By Lemma~\ref{forest} for two inputs on key zero, \eqref{diff} implies
\[
              (m\times m)\{(b,b'):f(b)=f(b')\}=0 .
\]
This makes $f_*m$ atomless and proves the sampling assertion for real names
in part 2 of Lemma~\ref{sampler}.

\section{Continuity after adding full random inputs}\label{sec:compress}

Even if a directed union is dense in $Y$, the early random extensions
need not have dense union in $\samp YE$. We prove the needed density
for the fixed algebras.

\subsection{Moving finitely many cylinders simultaneously}

For pairwise disjoint nonempty regions $L_1,\ldots,L_e$ with $e\ge1$, put
$\GG_{\vec L}=\prod_i\GG(L_i)$. For $b=(k,z)\in\Om$ let $[b|n]$ denote
the cylinder with key $k$ and prefix $z\restriction n$.

\begin{definition}\label{compress}
An action on $Y$ has the \emph{compression property} if, given these regions,
$0<q\in Y$ and $\eps>0$, we may choose finite nonempty disjoint index sets
$F_i$ with $F=\bigsqcup_i F_i$ and pairwise disjoint cylinders $D_a\subseteq L_i$
for $a\in F_i$, covering a proportion $>1-\eps$ of each $L_i$, as follows.
The event in $\samp YF$ given by the box conditions $b_a\in L_i$ for
$a\in F_i$ and
\begin{equation}\label{C}
 \bigwedge_{N<\omega}\ \bigvee_{n\ge N}\ \bigvee_{g\in\GG_{\vec L}}
 \left(gq\ \wedge\
    \val{\forall a\in F\quad g:D_a\to[b_a|n]\text{ is a single replacement}}\right)
\end{equation}
must be nonzero. The level and the group element are common to all the
cylinders and may depend on the tuple of inputs.
\end{definition}

\begin{lemma}\label{maintain}
The forest action has the compression property. It is preserved under
each of the following operations.
\begin{enumerate}
\item Append a full random point fixed by $\GG$.
\item Append a full input in $\Om$ on which $\GG$ acts diagonally.
\item Take the common product with a pointwise fixed factor $W$ over
$D_0\io Y^\GG$.
\item Take the completion of a directed union with coherent equivariant
complete embeddings.
\end{enumerate}
\end{lemma}
\begin{proof}
In the forest take a finite condition below $q$. Subdivide the $L_i$
so that every resulting cell has just one terminal label requirement.
Within each cell take cylinders covering the required proportion, leaving
a nonempty clopen remainder. Let each target input lie in its cell, with
all targets distinct. For sufficiently large $n$ move the specified cylinders
inside each cell to their respective target cylinders. Partition the two
nonempty clopen remainders into equal numbers of cylinders and pair them.
This move preserves the Boolean value of the chosen condition since the label
was constant in the cell. The argument works also over a fixed prefix.

For part 1 choose an old $q$ forcing that the section $K$ of a given new
positive event has probability $>\delta>0$. Use the old positive event
\eqref{C} for $q$. In the extension by the old algebra and the target inputs,
on that event choose a sequence of witnesses with increasing $n$. The
corresponding moved sections $gK$ all have mass $>\delta$ there. Their
limsup has mass at least $\delta$, so the appended random point can be
required to belong to it. Fubini permits this order of the random inputs.

For part 2 first choose a sufficiently small cylinder $H$ and a positive old
$q$ forcing that the section on $H$ has relative mass $>\delta>0$.
Use a sufficiently fine countable partition and choose a piece with positive
intersection, strengthening to a rational lower bound. Make the losses
from $L_i$ smaller than half the required relative error. Apply the old
property on the nonempty $L_i\setminus H$ with a smaller error. All the
moves now fix $H$ pointwise. Apply the same limsup argument on $H$.

For part 3 take a rectangle $q\wedge v$ below the proposed condition,
where $v\in W$ and $q\le\pi_{D_0}v$. The old positive event \eqref{C}
implies $\pi_{D_0}v$, hence is compatible with $v$ in the product.
In the extension with the recomputed random inputs its intersection with
$v$ is positive by \eqref{rect}. It witnesses the required property since
$\GG$ fixes $v$ and the separate embedding of $\samp YF$ preserves the
countable operations in \eqref{C}. For part 4 strengthen to an early condition. Its
positive event \eqref{C} persists since the natural map on the random
extensions is complete and the action is coherent.
\end{proof}

\subsection{A local density argument}

\begin{theorem}\label{fixed}
Suppose the actions on the early algebras have the compression property.
\begin{enumerate}
\item If $Y$ is the completion of an equivariant directed union of
$Y_i$, then
\[
       (\samp YE)^\GG=\dirlim_i(\samp{Y_i}E)^\GG ,
\]
where the right hand side denotes the completion of the union.
\item If $Y=Y_0\times_{D_0}W$ with $D_0\io Y_0^\GG$ and $W$ fixed,
then
\[
       (\samp YE)^\GG=(\samp{Y_0}E)^\GG\times_{D_0}W .
\]
\end{enumerate}
Both equalities use the natural embeddings.
\end{theorem}
\begin{proof}
For each finite input set $B$, call an event \emph{old} in case 1 if it
comes from some $\samp{Y_i}B$. In case 2 use just the \emph{finite unions}
of rectangles $z\wedge v$ in $\samp YB$, for $z\in\samp{Y_0}B$ and $v\in W$,
using the separate complete embeddings. Their positivity is given by
\eqref{rect}. Old events are closed under finite Boolean operations, the
action, and reindexing along injections. In case 2 every positive old event
contains a positive old rectangle. Whenever we lift an arbitrary join from
a subtuple we use the complete embedding that appends full random inputs
over the same $Y$.
For an early event or an old rectangle, integrating over some of the inputs
and comparing to a rational gives an old event on the remaining inputs.
For a rectangle use the old integral of $z$ on $v$ and zero elsewhere.

We prove a local assertion. For $e$ disjoint nonempty regions $L_i$, on
the box $b_i\in L_i$ every $\GG_{\vec L}$-invariant event is the join of
the old events below it. Induct on $e$ simultaneously for all choices
of regions. For $e=0$ this is density in $Y$. Subtract from a proposed
counterexample the join of all old events it contains. The remainder $p$
is invariant since the family of old events is stable under the local group.
Suppose $p>0$. It contains no positive old event.

\key{Avoiding several configurations}
Use a finite family of inputs $B=\bigsqcup_i B_i$ with all inputs of $B_i$
in $L_i$. A configuration $f$ selects one input from each $B_i$. Write
$p_f$ for the copy of $p$ read on these inputs. All complements in this
argument are taken in the corresponding box. We claim
\begin{equation}\label{avoid}
             w\wedge\bigwedge_{f\in\mathcal F}\neg p_f>0
\end{equation}
for any positive old event $w$ on the box and finite set of configurations
$\mathcal F$.

Otherwise take a counterexample with a minimum number of configurations,
shrinking $w$ to an old rectangle in case 2. Fix $f_0\in\mathcal F$.
Let $E_0$ be its selected indices and $J=B\setminus E_0$. Put
\[
             v=w\wedge\bigwedge_{f\ne f_0}\neg p_f .
\]
By minimality $v>0$ and by assumption $v\le p_{f_0}$. Write $\prob_J$
for integration in the $J$ inputs with normalized laws on their regions.
By Fubini, projection to $\samp Y{E_0}$ on the box is the event
$\prob_J(v)>0$. The normalized laws from $m_0$ on the regions have the
same null sets as the restricted input laws, so this choice does not change
the projection. If there are no other configurations this is already a
positive old event below $p_{f_0}$, which is impossible. Otherwise let
$d=|\mathcal F|-1>0$. Take a rational $\delta>0$ such that
$\prob_J(v)>4d\delta$ on a positive event.

For $f\ne f_0$ let $I_f$ be the intersection of its selected indices with
$E_0$. Then $|I_f|<e$. For a fixed clopen set $H_f$ using just the
$J$ inputs selected by $f$, consider
\begin{equation}\label{approx}
             \prob_J\big((\neg p_f)\mathbin{\triangle}H_f\big)<\delta .
\end{equation}
This event uses only $Y$ and the $I_f$ inputs. It is invariant under the
local groups for the regions represented in $I_f$. Indeed, $f$ uses
only one input per region. The relevant local groups fix pointwise the
other regions whose inputs are used in the integral, and unused variables
integrate out. More precisely, put $J_f=\operatorname{ran}(f)\cap J$.
Within the box the integrand uses only $I_f\cup J_f$. Integrating first
over $J\setminus J_f$ contributes a factor one, even when the action
changes the probability on these unused coordinates. Thus the induction hypothesis makes \eqref{approx} a join
of old events below it. This remains so on lifting to $\samp Y{E_0}$.

Where $\prob_J(v)>4d\delta$, separability of the measure algebra allows
the choices in \eqref{approx} for all $f\ne f_0$ simultaneously. The lists
of clopen sets are countable in number, so one fixed list works on a positive
event. There we also have
\[
          \prob_J\Big(w\cap\bigcap_{f\ne f_0}H_f\Big)>2d\delta .
\]
This last event is old. Distribute finite meets over the joins in
\eqref{approx} to obtain a positive old event below this last inequality
and all of \eqref{approx}. On this old event $\prob_J(v)>d\delta$.
We have found a positive old event below $p_{f_0}$ and hence, after
renaming, below $p$, a contradiction. This proves \eqref{avoid}.

\key{Compression}
Let $\eta$ be the normalized product law on the original box. Take a
condition forcing that the section $K$ of $p$ has $\eta(K)>a>0$. In case 1
take an early $q$ and in case 2 take $q\wedge v$, $q\in Y_0$, $v\in W$,
$q\le\pi_{D_0}v$. Apply \eqref{C} to $q$ in the early algebra, with
$e\eps<a/2$. Its positive event is old in case 1. In case 2 intersect it
with $v$ to get a positive old event. Apply \eqref{avoid} to this event
and all choices of one index in each $F_i$ from \eqref{C}.

It follows that in some $Y$-extension there is a positive measure set
of target tuples satisfying the compression event and avoiding $p_f$
for all configurations. For almost every such tuple, for each $f$ the
relative mass of $K$ in $C_{f,n}=\prod_i[b_{f(i)}|n]$ tends to zero.
This is dyadic differentiation on the product, pulled back by finitely
many coordinate projections. Fix such a tuple. For arbitrarily large $n$
we have a witnessing $g$ with $gq$ true and also $v$ true in case 2.
The action fixes $v$. By \eqref{push} and the single replacements on the
source boxes $D_f=\prod_iD_{f(i)}$,
\[
          a<(g_*\eta)(K)
          \ \le\ e\eps+\sum_f\eta(D_f)\,\eta(K\mid C_{f,n}).
\]
Here the omitted part has \emph{source} weight below $e\eps$ and each
normalized source cell maps to the normalized target cell. The finite sum
tends to zero, a contradiction. This proves the local assertion.

Finally the complement of the collision set is covered by countably many
boxes of disjoint cylinders. Restrict any globally invariant positive event
to such a box where it stays positive and take an old positive event below
the restriction. Its full orbit join lies below the original event. In case
1 the join belongs to the corresponding early fixed algebra.
In case 2 first take a positive old rectangle $z\wedge v$. Its orbit join
is $(\bigvee_g gz)\wedge v$ since $\samp{Y_0}E$ itself embeds completely.
The first factor now belongs to $(\samp{Y_0}E)^\GG$. By \eqref{rect}, finite
unions of these fixed rectangles form a copy of the rectangle algebra
of $(\samp{Y_0}E)^\GG\times_{D_0}W$. The density just proved shows that
this copy is dense in the new fixed algebra. Taking completions proves the
second equality.
\end{proof}

\section{Two readings of the same event}\label{sec:states}

We now define the full data for Lemma~\ref{sampler}. The key point is to
compare one genuine input with a specified copy of a possible sample.
For closure under repeated use we need finite lists of specified copies
and additional inputs.

\subsection{Algebras and readings}

Use finite index sets, with disjoint copies when necessary. We can code
everything using standard finite sets and their injections. Give a family of
algebras $A_F$ with compatible $\GG$-actions and equivariant complete
embeddings along injections, respecting identities and composition.
Require the compression property for each $A_F$ and $A_G\fa A_F$ for
$G\subseteq F$. Set
\[
            Y=A_\varnothing,\qquad X=Y^\GG,\qquad
            U_E=(\samp YE)^\GG .
\]
Input reindexing gives natural complete embeddings on the $U_E$. Give
complete embeddings
\begin{equation}\label{read}
      j_F^E: U_{F\sqcup E}\longrightarrow\samp{A_F}E,\qquad
      \operatorname{im} j_F^E=(\samp{A_F}E)^\GG .
\end{equation}
For $F=\varnothing$ this is the inclusion, denoted by $j_Y$.
These maps are natural for injections on $F$ and $E$ separately.
For instance, for $v\in U_{G\sqcup E}$ and $G\subseteq F$ we can enlarge
to $F$ before reading or read by $j_G^E$ and then lift by $A_G\io A_F$.
We write $j_F^E(v)$ for this common value. When only $E$ is used, this
says the reading on $Y$ is unchanged by $Y\io A_F$.

For a single position $p$ put
\[
     B=\samp Yp,\quad A=A_{\{p\}},\quad U=U_{\{p\}},\quad
     j=j_{\{p\}}^\varnothing,\quad Z=B\times_U A .
\]
In $B$ use the actual input. In $A$ use $j$. The positions in $A_F$
need not be independent over $Y$.

\subsection{The required states}

For a nonempty finite $F$ a table $\mathcal D=(D_i:i\in F)$ consists of
pairwise disjoint cylinders. For each table fix a countably piecewise prefix
bijection
\[
       h_{\mathcal D}:\Om\longrightarrow
             \Om\setminus\bigcup_{i\in F}D_i .
\]
Partition the range into cylinders, finitely many in each key, and pair
them with the whole source keys. The map and its inverse preserve null sets.
Use it coordinatewise on tuples. For $G\subseteq F$ put
$D_G=\prod_{i\in G}D_i$ and let $m_{\mathcal D,G}$ be the normalized
product law there.

\key{The first direction}
In the $A_F$-extension specify a state $\rho_{\mathcal D}$ on the old
algebra $Y$. For every $G\subseteq F$, finite $E$, $v\in U_{G\sqcup E}$
and fixed cylinder box $H\subseteq\Om^E$, require
\begin{equation}\label{rho}
\begin{aligned}
 &\rho_{\mathcal D}\left(
   \int_H\int_{D_G}
   \one_{j_Y(v)}(z,h_{\mathcal D}(w))\,dm_{\mathcal D,G}(z)\,dm_\Om^E(w)
                 \right)\\[-1pt]
 &\hspace{5em}=\int_H\one_{j_F^E(v)}(w)\,dm_\Om^E(w).
\end{aligned}
\end{equation}
Indicators refer to random sections. The expression inside the state is
a bounded $Y$-name. Empty products are one-point probability spaces.
In particular $G=E=\varnothing$ says that the state takes the current
generic truth values on $X$. For each $0<q\in Y$, nonempty region $L$
and $\eps>0$, require that some nonempty finite $F$ and a table on $F$ exist with all cylinders in $L$,
$m_0(L\setminus\bigcup_iD_i)<\eps$, each $m_0(D_i)<\eps$, and
\begin{equation}\label{rhop}
                     \val{\rho_{\mathcal D}(q)>0}_{A_F}>0 .
\end{equation}
The same state is used throughout each table. There are countably many
tables in the standard indexing.

\key{The reverse direction}
In the $B$-extension specify a state $\tau$ on the old algebra $A$. For
$v\in U_{\{p\}\sqcup E}$ and fixed boxes $H$ require
\begin{equation}\label{tau}
 \tau\left(\int_H\one_{j_{\{p\}}^E(v)}(w)\,dm_\Om^E(w)\right)
     =\int_H\one_{j_Y(v)}(b_p,w)\,dm_\Om^E(w).
\end{equation}
On the right $b_p$ is already present in the $B$-extension. The empty
$E$ case says that $\tau$ takes the current truth values on $U$.
Also require
\begin{equation}\label{taup}
    0<a\in A\quad\Longrightarrow\quad
     \exists g\in\GG\quad\val{\tau(ga)>0}_B>0 .
\end{equation}
The $g$ in \eqref{taup} acts on $A$ and fixes $j[U]$ pointwise.
Both box identities extend to fixed Borel sets, since changes on the
two sides are bounded by the probability of the symmetric difference.

\begin{definition}\label{data}
The preceding algebras, actions, maps \eqref{read}, and names satisfying
\eqref{rho}--\eqref{taup} form the data of a sampler.
A map of samplers consists of coherent equivariant complete embeddings
on all $A_F$ commuting with \eqref{read} and preserving states in each
square $A_G\fa A_F$. Use natural embeddings for the full input extensions.
The values of $\rho_{\mathcal D}$ and $\tau$ on old elements are to agree
along the maps as real names. For example, for embeddings $k:Y\to Y'$ and
$k_F:A_F\to A'_F$ require
$k_F(\rho_{\mathcal D}(q))=\rho_{\mathcal D}'(k(q))$ on each $q\in Y$,
where real names are mapped by their Boolean values.
\end{definition}

\subsection{Both quotients of the amalgam}

\begin{theorem}\label{both}
With the data of Definition~\ref{data}, we have $B\fa Z$ and $A\fa Z$.
\end{theorem}
\begin{proof}
In the $B$-extension mix the countably many states
$a\mapsto\tau(ga)$ with strictly positive weights. It takes the current
truth values on $U$ and thus factors through the classes modulo the
$U$-generic. Write $e(a)$ for the event in $B$ that its value is positive.
Next translate this state \emph{name} by the action on $B$ and again mix
over the group with strictly positive weights. This leaves the truth
values on $U$ unchanged and makes the positivity event equal to
\[
                         \bigvee_g ge(a)=\pi_U e(a).
\]
Here we used $B^\GG=U$. For every $0<u\le\pi_Ua$, apply \eqref{taup}
to $a\wedge u$ to get $e(a)\wedge u>0$. Also $e(a)\le\pi_Ua$.
Hence $\pi_U e(a)=\pi_U a$. This proves strict positivity on the
old classes. By \eqref{factor} they are dense in $Z/B$, so extension
to the completion proves $B\fa Z$.

To get the other direction, for every table and $i\in F$ embed $A$ in
$A_F$ at position $i$. In the $A_F$-extension define a state on $B$ by
\[
               \sigma_{\mathcal D,i}(x)
                       =\rho_{\mathcal D}\big(m_0(K_x\mid D_i)\big).
\]
By \eqref{rho} for $G=\{i\}$ and $E=\varnothing$ it gives the current
$A$ truth values on $U$. In the $A$-extension integrate this state name
element by element against a strictly positive state on $A_F/A$. Such a
state exists by the hypothesis on the finite system. If the value at $x$
can be positive in $A_F$, it has a positive rational lower bound on some
positive condition there. Projecting that condition to $A$, the integral
is positive on a positive condition of $A$.

Given $0<x\in B$, choose $0<q\in Y$, a key and $a>0$ such that $q$ forces
the relative probability of $K_x$ in this key above $a$. Take a table
from \eqref{rhop} on the key with omitted mass less than $a/2$. In the
$A_F$-extension
\[
       \sum_{i\in F} m_0(D_i)\sigma_{\mathcal D,i}(x)
                            \ge (a/2)\rho_{\mathcal D}(q).
\]
Indeed the corresponding inequality holds inside $Y$ with right side
$(a/2)\one_q$ and we apply one positive linear functional to the sum.
The right side can be positive, so some term can be positive. Mix the
integrated states in $A$ over all tables and distinguished positions.
Every positive $x$ can now have positive value. Translating the name
and mixing over the action on $A$ gives strict positivity as before,
using $A^\GG=j[U]$ and applying possible positivity to $x\wedge u$
for $0<u\le\pi_U x$. This proves $A\fa Z$.
\end{proof}

\subsection{Initial data}

\begin{lemma}\label{squeeze}
It suffices to verify \eqref{rho} or \eqref{tau} on a dense Boolean
subalgebra of the source $U_{G\sqcup E}$ or $U_{\{p\}\sqcup E}$, respectively.
The identities then also hold for bounded real names on the source.
\end{lemma}
\begin{proof}
For a fixed box both sides are monotone and finitely additive in the event,
and have the same value on the unit. The embedding on the right is complete.
Each event $v$ is the join of elements of the dense subalgebra below it.
In the right prefix extension the section of the image of $v$ is the
essential union of the sections of those images. Otherwise a condition
forcing a positive remainder would give a nonzero element of the prefix
followed by the full inputs, below the image of $v$ and disjoint from
all those images.

Thus finite subunions approximate the right hand integral from below to
arbitrary accuracy, since a join in a probability algebra is achieved by
a countable subfamily. A finite list of old elements chosen in that extension
is itself an old list. Do the same for the complement to squeeze the left
side between arbitrarily close bounds. No countable additivity of the
state is used. Uniform simple approximation handles bounded real names.
\end{proof}

\begin{lemma}\label{birth}
For $R\fa T$ the initial sampler of Lemma~\ref{sampler} exists.
\end{lemma}
\begin{proof}
Work in the $R$-extension, writing $T_*=T/R$. Use
\[
           Y=S(T_*),\qquad A_F=S(T_*)\times T_*^F,\qquad U_E=T_*^E .
\]
Only forests and inputs are moved by $\GG$. Positions in $F$ are read
by the separate product factors, and those in $E$ by sampling. To check
\eqref{read}, first add the $T_*^F$ factors and use Lemma~\ref{forest}
with the old label order. The resulting product is the completion of
the same joint forcing product. Reindexing gives the specified naturality.
The required relative states for $A_G\fa A_F$ follow from the remaining
finite products. Use Lemmas~\ref{stateforest} and~\ref{maintain} for the
forest and its fixed-factor extensions.

Fix a table $\mathcal D$. In the $A_F$-extension choose an ultrafilter
on the old $Y$ containing $[D_i:t]$ for each $t$ in the corresponding
$T_*$-generic in position $i$. On the complement of the cylinders require
also all finite forest conditions transported from the current forest
generic by $h_{\mathcal D}$. These requirements have the finite intersection
property by subdivision into disjoint cylinders and compatibility within
each coordinate filter. Let the ultrafilter state be $\rho_{\mathcal D}$.
Given a finite condition $q$ and region $L$, partition $L$ by sufficiently
small cylinders refining the terminal requirements of $q$. On the complement
transfer the remaining requirements of $q$ back by $h_{\mathcal D}^{-1}$.
Only finitely many pieces are used because $q$ involves finitely many keys.
Put the corresponding labels in the separate $T_*$ factors. The resulting
positive rectangle forces $q$ into the chosen ultrafilter, giving \eqref{rhop}.
For an arbitrary positive element first strengthen to a finite condition.

Check \eqref{rho} for a finite Boolean combination of $T_*$-rectangles.
At each slot strengthen successively below or to incompatibility with
each of the finitely many labels tested there. Each pin generic contains
a condition deciding this whole list. In the forest take a common finite
level on each relevant key. This does not require meets in the label order.
On $D_i$ a positive or negative decision of the tested label in the
$i$th generic gives a whole-cylinder requirement in the ultrafilter with
that decision. On each key used in $H$, membership of a tested label is
clopen by a finite level decision of the current forest. Transport these
finitely many decisions by $h_{\mathcal D}$. Together the requirements
in the ultrafilter force the inner integral to give the same value as the
prescribed reading on the right for the entire Boolean combination.
Apply Lemma~\ref{squeeze} to obtain the identity on all events.

For the reverse state take in the $B$-extension an ultrafilter on the old
$A=Y\times T_*$ containing the current forest generic on the first factor
and $F(b_p)$ on the second. These rectangular demands have the finite
intersection property. We make no joint genericity assertion about the
two filters. Simultaneous decisions in the sampled filter and finite
clopen decisions on the remaining inputs again give \eqref{tau} on
finite Boolean combinations of rectangles. Use Lemma~\ref{squeeze} to conclude.
For $a>0$ take a positive rectangle $q\times t\le a$. The event
$t\in F(b_p)$ is possible in $B$ and $\bigvee_g gq=1$, so some $gq$ is
compatible with it. This gives \eqref{taup}.

Restoring the prefix $R$, pull the states back by the quotient maps to
states on the full old algebras. On the relevant prefix generics the
sections above are exactly the quotient readings. Finite formats, tables
and group elements witnessing possible positivity can be decided by
strengthening an $R$-condition. We now have $X=R$, $U\simeq T$ and
$A=Y\times_R T$, with the two claimed readings. The assertion for continuous
functions was proved at the end of Section~\ref{sec:forest}.
\end{proof}

\section{Preserving the data}\label{sec:preserve}

We verify all the operations of Lemma~\ref{sampler}. The random extensions
require some care because the states on the two sides use different
prefixes.

\subsection{Extending a state along a random input}

\begin{lemma}\label{RN}
In a $P_0$-extension suppose that $\sigma$ is a state on an old algebra
$L$. Let $w$ have a standard law $\gamma$ as above. Take a Borel map $h$ coded in the ground model whose pushforward law is absolutely continuous with respect to
the law of the input appended in $L'=L*\B(S)$. In the extension by
$P_0*\B_w$ there is a state $\sigma'$ on the old $L'$ extending $\sigma$
such that, for each fixed box $J$ and $v\in L'$,
\begin{equation}\label{RNid}
       \int_J\sigma'(v)(w)\,d\gamma(w)
        =\sigma\left(\int_J\one_{K_v}(h(w))\,d\gamma(w)\right).
\end{equation}
Here $\sigma'(v)$ on the left is read as a random variable in the
$P_0$-extension. The same identity holds for old bounded real names on $L'$.
\end{lemma}
\begin{proof}
In the $P_0$-extension the right hand side gives a finitely additive
functional of $J$ on the algebra generated by fixed boxes, dominated by
$\gamma$. Thus it is uniformly continuous in the measure distance and
extends to the whole measure algebra, where it is countably additive.
Use its Radon--Nikodym derivative for $\sigma'(v)$. Absolute continuity
of the pushforward makes evaluation of sections independent of versions.
The equations for finite additivity and normalization hold modulo null
sets for each old instance. Hence the random extension satisfies all
old instances at once. For an element of $L$ the derivative is constant
with value given by $\sigma$. Uniform approximation gives the last claim.
\end{proof}

\subsection{The algebras after each operation}

By Lemma~\ref{maintain} the compression requirements persist for all
$A_F$. For the squares involving $A_G\fa A_F$ use Lemma~\ref{rules}
and, at a continuous limit, Lemma~\ref{limits}. The fixed algebras
$U_E$ after the four operations of Lemma~\ref{sampler} are as follows.
\begin{center}
\renewcommand{\arraystretch}{1.34}
\begin{tabular}{@{}lll@{}}
\toprule
Operation & New $A_F$ & New $U_E$\\
\midrule
Common fixed random point $r$ & $A_F*\B_r$ & $U_E*\B_r$\\
Common product & $A_F\times_{D_0}W$ & $U_E\times_{D_0}W$\\
Diagonal input $*$ & $\starred{A_F}$ & $U_{\{*\}\sqcup E}$\\
Continuous limit & $\dirlim_i A_{F,i}$ & $\dirlim_i U_{E,i}$\\
\bottomrule
\end{tabular}
\end{center}
The first and third rows use Fubini, \eqref{fixedrandom} and reindexing.
The second and fourth rows use Theorem~\ref{fixed}. The same computation
on each $(\samp{A_F}E)^\GG$ gives the new readings \eqref{read} with their
naturality. To see this explicitly in the product row, apply
Theorem~\ref{fixed} on the source and target sides separately and put
\[
          v\wedge t\ \longmapsto\ j_F^E(v)\wedge t ,
          \qquad v\in U_{F\sqcup E},\quad t\in W .
\]
Since $j_F^E$ agrees with the specified inclusion on $D_0$, its argument
and image have the same projection to $D_0$. By \eqref{rect} the formula
defines an isomorphism on finite Boolean combinations. The two rectangle
algebras have just been proved dense in the respective fixed algebras.
The isomorphism extends uniquely to their completions. All reindexing
squares commute on rectangles and hence on the completions.

In the third row use the old $j_F^{\{*\}\sqcup E}$, so $*$ is
an additional input, disjoint from the positions in $F$. In the fourth row the
coherent isomorphisms between the fixed algebras extend to isomorphisms
of their completions by the density proved in Theorem~\ref{fixed}.

We check the compatibility and positivity of the states in each row.

\subsection{A common fixed random point}

For $\rho_{\mathcal D}$ use Lemma~\ref{RN} with $P_0=A_F$, $L=Y$ and
$h=\id$. For $\tau$ take $P_0=B$, $L=A$ and $h=\id$.
Let $v\in U_{G\sqcup E}*\B_r$. Integrate both sides of the proposed new
\eqref{rho} over $r$ on a fixed box $J$. By \eqref{RNid} the integrated
left side is the old state applied to a name with an additional integral
in $r$. Inside the state only countably additive integrals occur, so
we can move the $r$-integral to the inside. Put
\[
                     u=m_r(K_v\cap J).
\]
This is a bounded real name on $U_{G\sqcup E}$. Lifting the name by
either complete embedding and then integrating the $r$-section gives
the same result as lifting $u$, by absoluteness for Borel measures of
coded sets. Thus the desired integrated equality is exactly \eqref{rho}
for $u$, which holds by Lemma~\ref{squeeze}. Equality on all boxes $J$
gives equality almost everywhere and hence in the random extension.
For \eqref{tau} the same computation uses the real input $b_p$ already
in $B$, exchanging $r$ with the other random inputs by Fubini.

For \eqref{rhop}, given a new positive element take an old $q$ forcing
its section to have measure above $a>0$. Use \eqref{rhop} for $q$ and
the prescribed region and error. The integral of the new value over all
$r$ is at least $a\rho_{\mathcal D}(q)$ by \eqref{RNid}. Thus the new
value can be positive. For \eqref{taup} choose the old $g$ for such a
$q$ on the $A$ side and use the same lower bound on $gq$ for the moved
section.

\subsection{A common product}

In the $A_F\times_{D_0}W$-extension extend $\rho_{\mathcal D}$ to
$Y\times_{D_0}W$ with the generic truth values on $W$. This is possible
because the state on $D_0\io X$ already takes those truth values there.
In fact a finite meet of elements of the $W$-generic has projection in
the $D_0$-generic. Any old $Y$ element incompatible with that meet has
state zero by the rectangle test. Thus the old state factors through the
quotient by this filter and can be extended on that quotient.

Put $Y'=Y\times_{D_0}W$ and $B'=\samp{Y'}p$. We have the separate
complete embeddings $B\io B'$ and $W\io B'$. In the $B'$-extension
first obtain $\tau$ from the $B$-generic. Use the $W$-generic to extend
it to $A\times_{D_0}W$ by the same filter argument. The two generics
agree on $D_0$, which suffices for this step. On rectangles of an old
$U$-value with a $W$-value both identities follow directly from the
old identities, since the extra coordinate has its generic truth value.
Apply Lemma~\ref{squeeze}.

For \eqref{rhop} strengthen a new positive element to $q\wedge t$ with
$t\in W$ and $q\le\pi_{D_0}t$. The old event
$\rho_{\mathcal D}(q)>0$ implies $\pi_{D_0}t$, so its positive Boolean
value is compatible with $t$ in the common product. For \eqref{taup}
take a positive rectangle $q\wedge t$ in $A\times_{D_0}W$ with
$q\le\pi_{D_0}t$. Choose the old $g$ so that $z=\val{\tau(gq)>0}_B>0$.
As $g$ fixes $D_0$ we have $z\le\pi_{D_0}t$. Thus $z\wedge t>0$ in $B'$
by \eqref{rect}, and there the extended state gives $g(q\wedge t)$
positive value.

\subsection{A diagonal input}

Write $Y^0=\starred Y$, $A_F^0=\starred{A_F}$ and $B^0=\starred B$,
using reordering of the full inputs. For $\rho_{\mathcal D}$ take
$P_0=A_F$, $L=Y$, $h=h_{\mathcal D}$ in Lemma~\ref{RN}. For $\tau$
take $P_0=B$, $L=A$, $h=\id$.

For $v\in U_{\{*\}\sqcup G\sqcup E}$ integrate the proposed new left side
of \eqref{rho} over the additional input $w_*$ on a cylinder $J$.
By \eqref{RNid} and Fubini it becomes
\[
 \rho_{\mathcal D}\left(
 \int_{J\times H}\int_{D_G}
 \one_{j_Y(v)}\big(h_{\mathcal D}(w_*),z,h_{\mathcal D}(w)\big)\,
 dm_{\mathcal D,G}(z)\,dm_\Om^{\{*\}\sqcup E}(w_*,w)\right).
\]
By the old \eqref{rho} with $*$ included among the remaining inputs
this equals the integral of the new right side on $J$. Likewise
\eqref{tau} uses the identity change on $*$ on both sides. This
explains the need for the extra inputs and the map $h_{\mathcal D}$ in
the original requirements.

For \eqref{rhop} let $K$ be a positive new event in $\starred Y$,
viewed as a random section. Given a nonempty region $L_0$ and error $\eps$,
choose a cylinder $H$ in a sufficiently fine partition and an old $q>0$
forcing relative mass of $K$ in $H$ above $a>0$. Make
$L_0\setminus H$ nonempty and $m_0(L_0\cap H)<\eps/2$. Apply the old
\eqref{rhop} on $L_0\setminus H$ with error below $\eps/2$. The range
of $h_{\mathcal D}$ then includes $H$ and its inverse has only finitely
many pieces there. Thus $q$ forces a fixed positive lower bound on
$m_\Om(h_{\mathcal D}^{-1}K)$. Equation~\eqref{RNid} yields possible
positivity of the new state. For \eqref{taup} first choose an old $q$
forcing a positive lower bound on one key and then an old $g$ witnessing
\eqref{taup}. Its fixed finite prefix replacement has bounded positive
density ratios on that key, so the moved section still has a positive
lower bound on $gq$. Apply \eqref{RNid} again.

\subsection{Continuous limits and the size bound}

In the $A_F$-extension take the compatible values of the earlier
$\rho_{\mathcal D}$ on the dense union of old $Y_i$, and extend the
state to $Y$. In the extension by $B=\samp Yp$ one has each of the
early $B_i=\samp{Y_i}p$ generics, since each $B_i$ embeds completely
in $B$. The old values of $\tau$ agree on the dense union of the
$A_i$ and likewise extend to $A$. Only density on the $A$ side was
used here. We have made no identification of $B$ with the completion
of the union of the $B_i$.

For old $v$, the section integrals are old bounded names, so both
identities persist on them. Theorem~\ref{fixed} gives density in the
source fixed algebras, and Lemma~\ref{squeeze} gives the identities on
all events. A positive $q$ or $a$ contains an early positive element,
so both possible positivity requirements persist.

Under CH, at birth from a $T$ of size at most $\la$ with a strictly
positive state, the finite conditions and finite products have dense
presentations of size at most $\la$. Subsequent operations with the size
bounds in Lemma~\ref{sampler} preserve this density bound by rectangles,
countable names for random conditions, and unions. Since the new $Y$
carries a strictly positive state, so do the $A_F$ by $Y\fa A_F$, and
the full random extensions do as well. All the completions therefore
have size at most $\la^{\aleph_0}=\la$. Actions, embeddings and the
specified states use at most $\la$ Boolean values, as there are countably
many standard index sets and tables and the states are named value by
value. The condition on arbitrary strictly positive states in a square
requires only the extension property, with no list of all these states
in the code.

\begin{proof}[Completion of the proof of Lemma~\ref{sampler}]
Definition~\ref{data} gives composable maps. Theorem~\ref{both} proves
\eqref{two}, Lemma~\ref{birth} provides the initial data, and the four
operations were just verified. Applying the diagonal input operation first
gives fixed algebra $U$. The common product over this $U$ with $A$ gives
\eqref{activate}, with the indicated maps. This proves Lemma~\ref{sampler}
and discharges the last premise of the main theorem.
\end{proof}

\subsection{The two outer measure witnesses}
The set $W=\bigcup_{\al<\la}H_{g_\al}$ of Proposition~\ref{addN} has full
$m$-outer measure, but \eqref{small} makes every subset of it of size
at most $\ka$ null. Thus $|W|=\chi$. The guard set has size $\ka$ and
full $m$-outer measure, and its intersection with $W$ is null.
In fact any probability $\nu$ witnessing \eqref{large} for $W$ is singular
to $m$. Let $Y$ be the selected subset and choose a countable subunion
$H$ of the $H_{g_\al}$ of largest $\nu$-measure, by taking the union of
a sequence approaching the supremum. Then all $H_{g_\al}\setminus H$ are
$\nu$-null. The change of measure in Lemma~\ref{reduction} and \eqref{small}
give $\nu^*(Y\setminus H)=0$. Thus $\nu(H)=1$ while $m(H)=0$.

\section*{Use of AI and verification status}
OpenAI Codex was used to develop the argument, write the manuscript
and check the proofs in several rounds of AI-assisted review.
No part of the argument has yet been checked and understood by a human.
A Lean formalization is in progress. The relative consistency theorem
has not been formally verified.

\noindent\small\copyright\ 2026 Haoxuan Ye.
Licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
\end{document}